\documentclass[11pt,a4paper]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{multirow}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage[labelfont=bf,font=small,tableposition=top]{caption}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!50!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newcommand{\keywords}[1]{\par\medskip\noindent\textbf{Keywords:} #1}

\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\Pr}
\newcommand{\SB}{\mathsf{SB}}
\newcommand{\SR}{\mathsf{SR}}
\newcommand{\MC}{\mathsf{MC}}
\newcommand{\IMC}{\mathsf{MC}^{-1}}
\newcommand{\ARK}{\mathsf{ARK}}
\newcommand{\Enc}{\mathsf{Enc}}
\newcommand{\SW}{\mathsf{SW}}
\newcommand{\RK}{\mathsf{RK}}
\newcommand{\hex}[1]{\texttt{0x#1}}
\newcommand{\HMAat}{\mathrm{HMA}_{\mathrm{at}}}
\newcommand{\HMArw}{\mathrm{HMA}_{\mathrm{rw}}}
\newcommand{\uR}{u_R}
\newcommand{\bl}{\mathsf{bl}}

\newcommand{\AHF}{\mathcal{A}_{\mathrm{H8F8}}}
\newcommand{\AHTF}{\mathcal{A}_{\mathrm{H3F6}}}
\newcommand{\AMM}{\mathcal{A}_{\mathrm{MM}}}
\newcommand{\AKPH}{\mathcal{A}_{\mathrm{KP\text{-}H8}}}
\newcommand{\AKPMM}{\mathcal{A}_{\mathrm{KP\text{-}MM}}}
\newcommand{\AUni}{\mathcal{A}_{\mathrm{Uni}}}
\newcommand{\AUniZ}{\mathcal{A}_{\mathrm{Uni}}^{0}}
\newcommand{\AZero}{\mathcal{A}_{\mathrm{ZeroHMA}}}

\newcommand{\cfill}[3]{\fill[#3] (#2,3-#1) rectangle ++(1,1);}
\newcommand{\ctxt}[3]{\node[anchor=center,inner sep=0pt,font=\scriptsize] at (#2+0.5,3-#1+0.5) {#3};}
\newcommand{\cgrid}[1]{%
  \draw[step=1,black!70,thin] (0,0) grid (4,4);
  \draw[black,semithick] (0,0) rectangle (4,4);
  \node[anchor=north,font=\footnotesize,inner sep=2pt] at (2,-0.14) {#1};
}

\begin{document}

\title{Key Recovery on 11-Round AES-192 in the Single-Key Setting}

\author{%
  Yantian Shen and Hongbo Yu\thanks{Corresponding author.}\\[0.6ex]
  {\normalsize Department of Computer Science and Technology, Tsinghua University, Beijing, China}\\[0.4ex]
  {\normalsize \href{mailto:shenyt22@mails.tsinghua.edu.cn}{\texttt{shenyt22@mails.tsinghua.edu.cn}}, \href{mailto:yuhongbo@mail.tsinghua.edu.cn}{\texttt{yuhongbo@mail.tsinghua.edu.cn}}}%
}
\date{}

\maketitle

\begin{abstract}
AES-192 consists of 12 rounds. In the standard single-key setting without weak-key assumptions, structural (non-biclique) key-recovery attacks stood at 9 rounds for over a decade and recently reached 10 rounds, leaving 11-round AES-192 open.

In this paper, we present structural key-recovery results on 11-round AES-192 in the single-key setting over the full $2^{192}$ key space. Building on an 11-round additive-split meet-in-the-middle (MITM) trail, we develop three techniques: (1) key- and ciphertext-independent backward-difference tables that remove nonlinear S-box evaluations from the online matching loop; (2) a multi-mask heavy-bin covering method that tests roughly ten parameter candidates per lookup without linearizing the AES S-box; and (3) a table-free 11-round key-to-trajectory bijection for low-memory recovery without root-multiplicity heuristics.

Combining these techniques yields trade-offs across attack models and memory regimes, with time measured in 11-round encryption equivalents and memory in 128-bit blocks. Under standard random-cipher scaling assumptions, we obtain a chosen-ciphertext attack in $2^{183.83}$ time using $2^{80}$ data and $2^{180.04}$ memory, as well as a known-plaintext attack in $2^{184.79}$ time using $2^{127.58}$ distinct known plaintexts and $2^{166.84}$ memory. At the low-memory end, an S-box-amortized variant uses $2^{40}$ chosen ciphertexts and $2^{37}$ memory to recover the key in $2^{189.24}$ encryption-equivalent time with an exact $50\%$ success rate ($2^{190.24}$ for $100\%$). All recovery pipelines are verified end-to-end on target-in-scope instances of 11-round AES-192.

\end{abstract}

% ============================================================================
\section{Introduction}
\label{sec:intro}
% ============================================================================

\paragraph{Background.}
The Advanced Encryption Standard (AES)~\cite{FIPS197,DR02} is the cornerstone of modern symmetric-key cryptography, standardized with 10, 12, and 14 rounds for 128-, 192-, and 256-bit keys, respectively. Understanding how many rounds of AES can be broken in the standard single-key setting—where a single master key is drawn uniformly at random from the full key space, with no related-key queries or weak-key assumptions—is one of the primary benchmarks of block-cipher cryptanalysis. In this setting, it is standard to distinguish \emph{structural shortcut attacks}, which exploit cross-round algebraic and diffusion properties of reduced-round AES and break down on the full cipher, from \emph{exhaustive-search accelerators} such as biclique cryptanalysis~\cite{BKR11}, which accelerate parts of a full-key-space sweep.

For AES-192, structural single-key cryptanalysis was pioneered by the Demirci--Sel\c{c}uk meet-in-the-middle (MITM) attack~\cite{DS08} and subsequently refined via differential enumeration and key-dependent sieving to reach 8 and 9 out of 12 rounds~\cite{DKS10,DFJ13,DF13,LJW14,LZ24ctrsa,DLW24}. Progress remained at 9 rounds for more than a decade. Very recently, Qin and Dong~\cite{QD26} adapted additive-split MITM techniques—originally developed for preimage attacks on AES-like hash functions~\cite{Sasaki11,BDGLSSW21,DHSLWH21,BGS22,CGLSZ24,CGLSZ25,ZHQD25}—to single-key block-cipher recovery, reaching 10-round AES-192 in both the chosen-ciphertext (CC) and known-plaintext (KP) models ($2^{88}$ CC, $2^{166.0}$ memory, $2^{186.1}$ time; $2^{126}$ KP, $2^{165.7}$ memory, $2^{187.5}$ time) while leaving 11-round single-key AES-192 as an open problem~\cite[Sect.~23]{QD26}.

\paragraph{Motivation and Challenges.}
Extending structural single-key cryptanalysis to 11 out of 12 rounds of AES-192—one round short of the full cipher—faces four technical challenges:
\begin{enumerate}
  \item \emph{Online S-box recomputation:} Extending an MITM trail by one additional round forces the online matching phase to evaluate a deep cascade of backward S-boxes for every candidate value of the shared parameter, degrading time complexity.
  \item \emph{The inner-loop bottleneck:} Even when inner S-boxes are precomputed into lookup tables, scanning candidates one by one across a large online search space still requires at least as many inner-loop iterations as exhaustive search over the same key fraction. Consequently, attacks that only save S-boxes per iteration can lose their advantage once non-S-box byte operations and loop overhead are counted.
  \item \emph{Ciphertext constraints in the known-plaintext model:} High-round additive-split trails~\cite{QD26} fix multiple linear relations on the ciphertext to bound forward lookup-table sizes. In the Known-Plaintext (KP) setting, where ciphertexts cannot be chosen, retaining those relations via passive subspace filtering thins the usable data pool and requires multi-pass repetition, whereas dropping all ciphertext constraints naively on an 11-round trail causes forward lookup tables to exceed $2^{192}$ memory.
  \item \emph{Memory overhead and heuristic assumptions:} Classical high-round MITM attacks on AES require large precomputation tables ($> 2^{170}$ blocks) and rely on heuristic Poisson models to estimate the number of valid internal states per key, raising the question of whether 11-round AES-192 admits attacks with practical memory and provable success probability.
\end{enumerate}

\paragraph{Our Contributions.}
We present structural, non-biclique key-recovery attacks on 11-round AES-192 in the single-key setting over the full $2^{192}$ key space. Table~\ref{tab:headline} summarizes our main results alongside prior single-key attacks on AES-192. The CC/KP success probabilities other than those of $\AZero$ use the heuristic scaling models stated in Section~\ref{sec:exp}; the low-memory $\AUni$/$\AZero$ variants are S-box-amortized exhaustive-search accelerators derived from the same structural trail. Our results cover four areas:
\begin{enumerate}
  \item \textbf{Decoupled offline difference tables for 11-round MITM (Sections~\ref{sec:backbone}--\ref{sec:htable}):}
  We build an 11-round additive-split trail that exploits the eight-round low-diffusion periodicity of the AES-192 key schedule alongside cross-round \texttt{MixColumns} cancellations. By separating the nonlinear backward computation and collapsing one redundant key byte algebraically, we precompute the entire backward S-box cascade into a compact $2^{128}$-entry table independent of both the master key and the ciphertext. Combined with a compact fixed-stride root table, this yields 11-round CC attacks in $2^{184.17}$ time ($\AHF$) and $2^{186.36}$ time with reduced memory traffic via bit-plane pre-filtering ($\AHTF$), using $2^{80.00}$ data and $2^{174.71}$ memory.

  \item \textbf{Multi-mask heavy-bin covering for sub-exhaustive matching (Section~\ref{sec:multimask}):}
  To avoid single-candidate scanning without linearizing AES S-boxes, we mask both sides of the matching equation using an on-the-fly algebraic mask family and apply offline greedy set cover to select 15 heavy buckets per backward state. Each online lookup into an inverted table tests roughly ten parameter candidates simultaneously in constant time, so non-colliding key candidates are never visited. The resulting CC attack ($\AMM$) runs in $2^{183.83}$ time ($2^{80.00}$ data, $2^{180.04}$ memory) and lies below matched 11-round exhaustive search across all ten accounted metrics. Relative to the converted 12-round biclique estimate ($2^{189.74}$ full-space 12-round encryptions), its $T_{204}$ complexity is lower by $5.05$ bits, traded against higher data and memory costs (Section~\ref{sec:accounting}).

  \item \textbf{Known-plaintext key recovery on 11-round AES-192 (Section~\ref{sec:kp}):}
  By extending backward cancellation by one further round and applying a three-row Round-1 \texttt{MixColumns} MDS elimination, we remove all ciphertext constraints while keeping every lookup table well below $2^{192}$. This yields single-key KP attacks on 11-round AES-192: $\AKPH$ recovers the key in $2^{184.79}$ time with $2^{127.58}$ distinct KP and $2^{166.84}$ memory ($2^{185.26}$ time under $2^{127.47}$ with-replacement i.i.d.\ random KP), while its multi-mask counterpart $\AKPMM$ ($2^{185.16}$ time, $2^{185.00}$ memory) also achieves sub-exhaustive loop counts in the KP model.

  \item \textbf{Practical-memory attacks and heuristic-free 1-to-1 bijection (Sections~\ref{sec:lowmem} and~\ref{sec:exp}):}
  Relaxing backward constraints while anchoring Round-10 inputs unifies low data and low memory in $\AUni$ ($2^{48.00}$ CC, $2^{46.32}$ memory, $2^{189.27}$ time) and leads to a table-free 1-to-1 bijection ($\AZero$) between master keys and valid 11-round trajectories. Requiring only $2^{40.00}$ CC and $2^{37.00}$ memory ($2\text{ TiB}$) with an L1-resident online working set, $\AZero$ achieves provable, heuristic-free key recovery in $2^{189.24}$ time at $P_s = 50.0\%$ and $2^{190.24}$ time at $P_s = 100\%$. These two regimes accelerate S-box evaluation while retaining exhaustive-scale loop counts and higher fine-grained byte-operation costs. Conditional black-box experiments exercise every recovery pipeline on 11-round AES-192; Section~\ref{sec:exp} delineates their scope.
\end{enumerate}

\paragraph{Concurrent Work.}
In a concurrent preprint, Wei, Wei, Zhang, and Cheng~\cite{WWZC26} apply two-depth Frobenius coset linearization to 11-round single-key AES-192, claiming a chosen-ciphertext attack in $2^{189.08}$ time at $P_s = 63.2\%$ ($2^{189.66}$ time at $P_s = 86.5\%$) with $2^{88}$ data and $2^{174.32}$ memory. As we show in Appendix~\ref{app:wwzc26}, however, that 11-round AES-192 attack is invalid: its Blue state enumerator and 22-byte offline root table suffer from a top-key degree-of-freedom deficit and a circular dependency (the required 5-byte root fiber has dimension zero under the outer key slice, and at most three bytes even without slicing), and its multi-structure time formula reuses a single Blue pass across pairwise disjoint Blue manifolds. Because it does not yield a valid sub-exhaustive recovery procedure, it is omitted from Table~\ref{tab:headline} and Figure~\ref{fig:pareto}.

\paragraph{Organization.}
Section~\ref{sec:prelim} reviews 11-round AES-192 and defines our complexity metrics. Section~\ref{sec:backbone} presents the unified 11-round additive-split trail. Sections~\ref{sec:htable} and~\ref{sec:multimask} develop our decoupled-table and multi-mask CC attacks, Section~\ref{sec:kp} presents the KP attacks, and Section~\ref{sec:lowmem} establishes the practical-memory and deterministic-bijection regimes. Section~\ref{sec:accounting} gives the detailed multi-metric comparison and trade-off analysis, Section~\ref{sec:exp} reports experimental verification, and Section~\ref{sec:conclusion} concludes. Appendix~\ref{app:specs} gives complete basis, root-DAG, and compilation specifications, and Appendix~\ref{app:wwzc26} analyzes the concurrent 11-round AES-192 claim of~\cite{WWZC26}.

\begin{table}[t]
\centering
\caption{Summary of single-key, full-key-space key-recovery attacks on AES-192. Memory $M$ is measured in 128-bit AES blocks. For our 11-round attacks, Time $T$ is measured in 11-round encryption equivalents ($T_{204}$, including all offline precomputation, table builds, and huge-memory accesses; see Table~\ref{tab:full_metrics}); 8--10-round prior rows quote their published $R$-round encryption units.}
\label{tab:headline}
\small
\setlength{\tabcolsep}{5.0pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ccccccl@{}}
\toprule
Rounds & Model & $P_s$ & Data ($D$) & Memory ($M$) & Time ($T$) & Reference \\
\midrule
8 / 12  & CP & ---      & $2^{113.0}$  & $2^{130.0}$  & $2^{140.0}$  & DF13~\cite{DF13} \\
9 / 12  & CP & ---      & $2^{125.3}$  & $2^{173.2}$  & $2^{183.8}$  & DLW+24~\cite{DLW24} \\
10 / 12 & CC & $63.2\%$ & $2^{88.0}$   & $2^{166.0}$  & $2^{186.1}$  & QD26~\cite{QD26}\textsuperscript{$\P$} \\
10 / 12 & KP & $63.2\%$ & $2^{126.0}$  & $2^{165.7}$  & $2^{187.5}$  & QD26~\cite{QD26}\textsuperscript{$\P$} \\
\midrule
\textbf{11 / 12} & CC & $50.1\%$ & $2^{80.00}$  & $2^{174.71}$ & $2^{186.36}$ & Sect.~\ref{sec:htable} ($\AHTF$) \\
\textbf{11 / 12} & CC & $50.1\%$ & $2^{80.00}$  & $2^{174.71}$ & $2^{184.17}$ & Sect.~\ref{sec:htable} ($\AHF$) \\
\textbf{11 / 12} & CC & $50.2\%$ & $2^{80.00}$  & $2^{180.04}$ & $\mathbf{2^{183.83}}$ & Sect.~\ref{sec:multimask} ($\AMM$) \\
\textbf{11 / 12} & CC & $68.1\%$ & $2^{80.00}$  & $2^{180.04}$ & $2^{184.54}$ & Sect.~\ref{sec:multimask} ($\AMM$, $r{=}2$) \\
\textbf{11 / 12} & \textbf{KP}\textsuperscript{a} & $52.8\%$ & $2^{127.58}$ & $2^{166.84}$ & $\mathbf{2^{184.79}}$ & Sect.~\ref{sec:kp} ($\AKPH$) \\
\textbf{11 / 12} & \textbf{KP}\textsuperscript{b} & $50.0\%$ & $2^{127.47}$ & $2^{166.84}$ & $2^{185.26}$ & Sect.~\ref{sec:kp} ($\AKPH$, i.i.d.) \\
\textbf{11 / 12} & \textbf{KP}\textsuperscript{a} & $50.3\%$ & $2^{127.58}$ & $2^{185.00}$ & $2^{185.16}$ & Sect.~\ref{sec:kp} ($\AKPMM$) \\
\textbf{11 / 12} & CC\textsuperscript{\S} & $50.1\%$ & $2^{48.00}$  & $2^{46.32}$  & $2^{189.27}$ & Sect.~\ref{sec:lowmem} ($\AUni$) \\
\textbf{11 / 12} & CC\textsuperscript{\S} & $50.0\%$\textsuperscript{*} & $\mathbf{2^{40.00}}$ & $\mathbf{2^{37.00}}$ & $2^{189.24}$ & Sect.~\ref{sec:lowmem} ($\AZero$) \\
\textbf{11 / 12} & CC\textsuperscript{\S} & $100\%$\textsuperscript{*}  & $\mathbf{2^{40.00}}$ & $\mathbf{2^{37.00}}$ & $2^{190.24}$ & Sect.~\ref{sec:lowmem} ($\AZero$, full) \\
\midrule
12 / 12 & CC & $50.24\%$ & $2^{80.00}$  & $2^{8.00}$   & $2^{188.88}$ & Biclique~\cite{BKR11}\textsuperscript{$\ddagger$} \\
11 / 12 & --- & $50.24\%$ & $\le 2$     & $\mathcal{O}(1)$ & $2^{191.01}$ & Exhaustive search \\
\bottomrule
\end{tabular}

\smallskip
\parbox{\textwidth}{\footnotesize \textsuperscript{$\P$}Updated revision (\texttt{arXiv:2612.47703}, Sect.~18, charging $1$ encryption per large-table access; $2^{184.39}$ CC and $2^{185.30}$ KP under our $T_{204}$ convention). An earlier ePrint version (\texttt{2026/3425}) reported a Frobenius-linearized 10-round CC variant ($D=2^{88.00}$, $M=2^{176.91}$, $T=2^{184.63}$ under S-box counting). \textsuperscript{a}Distinct-block KP (without replacement); under with-replacement i.i.d.\ KP, $\AKPMM$ achieves $T = 2^{185.65}$ at $D_{\mathrm{iid}} = (3/4)\cdot 2^{128} = 2^{127.58}$ and $T = 2^{185.40}$ at $D_{\mathrm{iid}} = 0.99\cdot 2^{128} = 2^{127.99}$. \textsuperscript{b}With-replacement i.i.d.\ uniform KP ($D_{\mathrm{iid}} = \ln(2)\cdot 2^{128} = 2^{127.47}$, yielding $2^{127.00}$ distinct pairs). \textsuperscript{*}Unconditional exact probability on every master key via proven 1-to-1 bijection. \textsuperscript{\S}S-box-amortized accelerator: the encryption-equivalent time advantage coexists with exhaustive-scale loop counts and higher fine-grained byte-operation costs. \textsuperscript{$\ddagger$}The published full-space estimate is $2^{189.74}$ 12-round encryptions. Linear success-probability scaling and conversion by $224/204$ give $\log_2 P_s+189.87$ in our $T_{204}$ units; the displayed value is at $P_s=50.24\%$.}
\end{table}

% ============================================================================
\section{Preliminaries and Complexity Model}
\label{sec:prelim}
% ============================================================================

\subsection{AES-192 Specification}
AES-192~\cite{FIPS197} acts on a 128-bit state viewed as a $4 \times 4$ matrix of bytes over $\F_{2^8} \cong \F_2[x]/(x^8 + x^4 + x^3 + x + 1)$, indexed column-major by $i = 4c + r \in \{0,\dots,15\}$ for column $c \in \{0,1,2,3\}$ and row $r \in \{0,1,2,3\}$ (throughout, we write $A[a..b]$ for the contiguous slice $(A[a],\dots,A[b])$ and $A[i_1,i_2,\dots]$ for a tuple of selected indices). A 192-bit master key $K = (W[0],\dots,W[5])$ ($N_k = 6$ 32-bit words) expands to 48 words $W[0..47]$ forming twelve round keys $\RK_r = (W[4r], W[4r+1], W[4r+2], W[4r+3])$ ($r = 0,\dots,11$):
\[
  W[j] =
  \begin{cases}
    W[j{-}6] \oplus \mathsf{SubWord}(\mathsf{RotWord}(W[j{-}1])) \oplus \mathrm{Rcon}_{j/6}, & 6 \mid j,\\
    W[j{-}6] \oplus W[j{-}1], & 6 \nmid j,
  \end{cases}
\]
for $j = 6,\dots,47$, where $\mathsf{RotWord}(a_0,a_1,a_2,a_3)^T = (a_1,a_2,a_3,a_0)^T$, $\mathsf{SubWord}$ applies the AES S-box $S$ byte-wise, and $\mathrm{Rcon}_k = (\mathrm{rc}_k, 0, 0, 0)^T$ with $(\mathrm{rc}_1,\dots,\mathrm{rc}_7) = (\hex{01}, \hex{02}, \hex{04}, \allowbreak \hex{08}, \hex{10}, \hex{20}, \hex{40})$. We write $\SW_k[r] = S(W[6k-1][(r+1)\bmod 4])$ for the $k$-th key-schedule S-box word ($k = 1,\dots,7$, $r \in \{0,1,2,3\}$). Across 11 rounds ($W[0..47]$), there are only 7 \texttt{SubWord} calls (28 key-schedule S-boxes) and four zero-\texttt{SubWord} round keys: $K_2 = W[8..11]$, $K_5 = W[20..23]$, $K_8 = W[32..35]$, and $K_{11} = W[44..47]$. Every 6-word window $W[s..s+5]$ ($0 \le s \le 42$) bidirectionally and uniquely determines $W[0..47]$.

Encryption begins with $X_0 = P \oplus \RK_0$, applies ten full rounds ($r = 0,\dots,9$)
\[
  Y_r = \SB(X_r),\quad Z_r = \SR(Y_r),\quad V_r = \MC(Z_r),\quad X_{r+1} = V_r \oplus \RK_{r+1},
\]
and omits $\MC$ in Round~11 ($r = 10$): $Y_{10} = \SB(X_{10})$, $Z_{10} = \SR(Y_{10})$, $C = Z_{10} \oplus \RK_{11}$. Here $\SR$ shifts row $r$ left by $r$ columns ($Z_r[i] = Y_r[\SR(i)]$) and $\MC$ multiplies each column by
\[
  M_{\MC} =
  \begin{pmatrix}
    \hex{02} & \hex{03} & \hex{01} & \hex{01} \\
    \hex{01} & \hex{02} & \hex{03} & \hex{01} \\
    \hex{01} & \hex{01} & \hex{02} & \hex{03} \\
    \hex{03} & \hex{01} & \hex{01} & \hex{02}
  \end{pmatrix},
  \qquad
  M_{\MC}^{-1} =
  \begin{pmatrix}
    \hex{0e} & \hex{0b} & \hex{0d} & \hex{09} \\
    \hex{09} & \hex{0e} & \hex{0b} & \hex{0d} \\
    \hex{0d} & \hex{09} & \hex{0e} & \hex{0b} \\
    \hex{0b} & \hex{0d} & \hex{09} & \hex{0e}
  \end{pmatrix}.
\]
{\sloppy Thus standard 11-round AES-192 evaluates $11 \times 16 = 176$ state S-boxes and $28$ key-schedule S-boxes ($204$ S-boxes total). For the original NIST FIPS~197 (2001) Appendix~C.2~\cite{FIPS197} key \texttt{00010203 04050607 08090a0b 0c0d0e0f 10111213 14151617} and plaintext \texttt{00112233 44556677 8899aabb ccddeeff}, the 11-round outputs are \texttt{1af4a182 c19ffd87 e9965c41 b760b3ef} (no final $\MC$) and \texttt{afb73eeb 1cd1b851 62280f27 fb20d585} (with final $\MC$). For the FIPS~197 Appendix~A.2 key \texttt{8e73b0f7 da0e6452 c810f32b 809079e5 62f8ead2 522c6b7b} and NIST SP~800-38A Appendix~F.1.3~\cite{SP80038A} plaintext \texttt{6bc1bee2 2e409f96 e93d7e11 7393172a} (referenced online by the May 2023 FIPS~197 update), the corresponding outputs are \texttt{655e214c 3b69478c 1e67420b 586281e7} and \texttt{fdcb6000 959aea7c af1261ec b99c671e}.\par}

\subsection{Complexity Model and Accounting Conventions}
In high-round MITM cryptanalysis, counting S-box lookups alone can hide substantial costs in random accesses to large tables, offline precomputation, bit-unpacking, or inner-loop control. To make all resource trade-offs explicit, we evaluate every attack under ten metrics covering both offline precomputation and online recovery (including temporary table-build cursors, oracle queries $D$, table zero-initialization, state evaluation, candidate filtering, and full 204-S-box key confirmations):
\begin{enumerate}
  \item \textbf{Data ($D$) and Peak Memory ($M$):} Total distinct non-adaptive CC or KP queries ($D < 2^{128}$) and peak memory $M = \max(M_{\mathrm{off}}, M_{\mathrm{on}})$ in 128-bit (16-byte) AES blocks across the offline and online phases.
  \item \textbf{Standard Encryption-Equivalent Metrics ($T_{204}$, $T_{176}$, $\mathrm{PureEnc}$):} Let $\mathrm{SBs}$ count all dynamically evaluated state, key-schedule, and auxiliary mask S-box lookups (including every $\Psi$ mask lookup in Section~\ref{sec:multimask} and every Stage-2 $S^{-1}(\uR)$ lookup in Section~\ref{sec:htable}; loop-unrolled constants incur no lookup, as noted in Section~\ref{sec:lowmem}), and let $\HMAat$ count 128-bit block accesses to tables larger than $1\text{ MiB}$. Normalizing by the $204$ total S-boxes (or $176$ state S-boxes) of 11-round AES-192 gives:
  \[
    \begin{aligned}
      \mathrm{PureEnc} &= D + \frac{\mathrm{SBs}}{176}, &
      T_{176} &= D + \frac{\mathrm{SBs} + \HMAat}{176}, \\
      T_{204} &= D + \frac{\mathrm{SBs} + \HMAat}{204}.
    \end{aligned}
  \]
  \item \textbf{Huge-Table Block Memory Accesses ($\HMAat$, $\HMArw$):} Every 128-bit block access to an array exceeding $1\text{ MiB}$ ($1{,}048{,}576$ B) is counted, including full zero-initialization writes and writes to the oracle tables ($T_{\mathrm{CC}}$ or $T_{\mathrm{KP}}$). Here $\HMAat$ charges $1$ per read, write, or read-modify-write ($\mathrm{RMW}$), whereas $\HMArw$ charges $1$ per read or write and $2$ per $\mathrm{RMW}$. Only buffers proved to fit within $1\text{ MiB}$ (L1 cache or registers) incur zero HMAs.
  \item \textbf{Fine-Grained Byte-Operation Metrics ($\mathrm{Sym}_{352}$, $\mathrm{Full}_{176}$, $\mathrm{Full}_{128}$, $\mathrm{Full}_{64}$):} Let $N_{\mathrm{byte}}$ count all non-S-box scalar byte operations---XORs, \texttt{xtime} calls, bit shifts/masks, comparisons, and compiled $\F_{2^8}$ multiplications (charging $4$ byte operations per non-identity reduced row echelon form (RREF) multiplication, and exact XOR+\texttt{xtime} counts in native evaluators). We report $\mathrm{PureEnc} + N_{\mathrm{byte}}/w$ for weights $w \in \{352, 176, 128, 64\}$.
  \item \textbf{Innermost Loop Counts ($\mathrm{RawLoops}$):} Total executed loop iterations across all phases. For multi-mask probing ($K$ bins probed per root, $\mathrm{Pois}(1)$ roots per outer state $B$, and $\mathrm{Pois}(1)$ candidates per probe; Section~\ref{sec:multimask}), we report both the \emph{exact leaf-tick count} per outer state,
  \[
    \mathrm{lp}_{\mathrm{ex}} = e^{-1} + (1 + e^{-1}) K + p_{\mathrm{hit}}
  \]
  (charging $e^{-1}$ for empty root lookups and $\E[\max(1, \mathrm{Pois}(1))] = 1 + e^{-1}$ per bin probe), and the \emph{all-5-level count} $\mathrm{lp}_{\mathrm{5lvl}} = 2K + 2 + p_{\mathrm{hit}}$ (separately counting the outer-state, root, bin-probe, candidate, and confirmation loop levels).
\end{enumerate}
At target success probability $P_s$, under uniform full-sweep accounting without an early-abort discount, matched without-replacement exhaustive search costs $\log_2 P_s + 192.00$. The published full-space 12-round biclique estimate~\cite{BKR11} is $2^{189.74}$ 12-round encryptions; linear scaling by $P_s$ and S-box conversion by $224/204$ yield $\log_2 P_s + 189.87$ in $T_{204}$ units ($2^{188.88}$ at $P_s=50.24\%$). Tables~\ref{tab:headline} and~\ref{tab:full_metrics} follow this full-sweep convention. (If early abort were analyzed separately, without-replacement exhaustive search and $\AZero$ would run an expected online fraction $1-P_s/2$, whereas a $\mathrm{Pois}(r)$ sweep with $P_s=1-e^{-r}$ would run an expected fraction $(1-e^{-r})/r=P_s/(-\ln(1-P_s))$, with offline precomputation and oracle collection undiscounted.) To benchmark operating points near $P_s \approx 50\%$, we use a \emph{fractional-pass sweep} $r = \lfloor r \rfloor + t/256$ in which the final pass restricts one independent outer-loop byte to a uniform random $t$-element subset $S_t\subseteq\F_{2^8}$, as illustrated in Algorithms~\ref{alg:amm} and~\ref{alg:zerohma}.

% ============================================================================
\section{The Unified 11-Round Additive-Split Trail}
\label{sec:backbone}
% ============================================================================

\paragraph{Problem Setting and Core Idea.}
Across 11 rounds of AES-192, full state diffusion and key-schedule mixing cause every state byte near the endpoints to depend on all 192 key bits, preventing classical MITM attacks from partitioning the master key into two independent byte subsets. Following the additive-split paradigm~\cite{QD26}, instead of splitting key \emph{positions}, we decompose every internal byte $S \in \F_{2^8}$ into an XOR sum $S = \hat{S} \oplus S_{\mathrm{red}}(\hat{B}, \uR)$ of a \emph{Blue} coordinate $\hat{S}$ (spanning 23 bytes $= 184$ bits of degrees of freedom, independent of $\uR$) and a \emph{Red} component $S_{\mathrm{red}}$ carrying all dependence on a single 1-byte parameter $\uR \in \F_{2^8}$ ($8$ bits, totaling $184 + 8 = 192$ bits).

By setting $S_{\mathrm{red}} = 0$ across the entire Round-7 input state ($X_{7,\mathrm{red}} = 0^{16}$) and imposing selected linear \emph{zero-Blue pins} ($\hat{S} = 0$, which stop unknown Blue values from mixing nonlinearly with $\uR$ inside chosen S-boxes), $\uR$ propagates through only a few S-boxes forward to the ciphertext $C$ and backward toward Round~1 (Figure~\ref{fig:unified_trail}). On pure-Red wires, $S_{\mathrm{red}}$ depends on $\uR$ alone; once it crosses an unpinned \emph{Red-active} S-box (an S-box whose input has a nonzero $\uR$-dependent term), $S_{\mathrm{red}}$ also depends on the free Blue input of that S-box, as in~\eqref{eq:r10_greens}. Define the shorthand Red symbols
\[
  \begin{aligned}
    A &= S^{-1}(\uR), \qquad B = \uR, \qquad C_{\mathrm{sym}} = S(\uR), \\
    v_B &= (\hex{02}B, B, B, \hex{03}B)^T, \qquad e_A = (A, 0, 0, 0)^T.
  \end{aligned}
\]

\paragraph{Blue Gauge Convention for Red-Active S-Boxes.}
Because a physical byte $S = \hat{S} \oplus S_{\mathrm{red}}$ is invariant under shifting the same offset between $\hat{S}$ and $S_{\mathrm{red}}$, we fix a unique coordinate convention (a \emph{gauge}) at every Red-active S-box by absorbing the entire nonlinear S-box output into $S_{\mathrm{red}}$---setting the output-side Blue coordinate to zero---and retaining the free Blue coordinate on the input side of the evaluation direction. Specifically: on an unpinned backward Red-active state S-box ($r\le 6$) we define $X_{r,\mathrm{red}}[i] := S^{-1}(\widehat{Y}_r[i]\oplus Y_{r,\mathrm{red}}[i])$ and set $\widehat{X}_r[i]=0$, retaining $\widehat{Y}_r[i]$ as the free Blue coordinate; on an unpinned forward Red-active state S-box ($r\ge 8$) we define $Y_{r,\mathrm{red}}[i] := S(\widehat{X}_r[i]\oplus X_{r,\mathrm{red}}[i])$ and set $\widehat{Y}_r[i]=0$, retaining $\widehat{X}_r[i]$ free; and on an unpinned Red-active key-schedule S-box ($\SW_3[3]$ and $\SW_2[0..3]$) we define $\SW_{k,\mathrm{red}}[r] := S(\widehat{W}[6k{-}1][(r{+}1)\bmod 4]\oplus W_{\mathrm{red}}[6k{-}1][(r{+}1)\bmod 4])$ and set $\widehat{\SW}_k[r]=0$. By contrast, an explicit zero-Blue pin (such as $\widehat{\RK}_{10}[4]=0$ on $\SW_7[3]$) constrains \emph{both} Blue sides to zero, whereas pure-Blue S-boxes have $S_{\mathrm{red}}=0$ on both sides and satisfy $\widehat{Y}=S(\widehat{X})$ (or $\widehat{\SW}=S(\widehat{W}_{\mathrm{in}})$). Output-zero gauges are therefore coordinate choices rather than constraints on a master key or trajectory: for example, $\widehat{X}_4[0]=\widehat{X}_4[4]=0$ at backward depth $\bl=2$ leaves $\widehat{Y}_4[0],\widehat{Y}_4[4]$ free, with physical input $X_4[i] = S^{-1}(\widehat{Y}_4[i]\oplus Y_{4,\mathrm{red}}[i])$. Likewise, any master key $K^{*}\in\{0,1\}^{192}$ uniquely determines $\uR^{*}=S(\RK^{*}_{10}[4])$, the pure-Red seed window $\widehat{W}[34..39] = W^{*}[34..39]\oplus W_{\mathrm{red}}[34..39](\uR^{*})$, and hence all 220 $\RK{+}\SW$ Blue coordinates ($12\cdot 16$ round-key bytes plus $7\cdot 4$ $\widehat{\SW}$ bytes) via the Blue key-schedule recurrences under $\widehat{\SW}=0$ on the six active positions, satisfying $\widehat{\RK}_r \oplus \RK_{r,\mathrm{red}}(\hat{B},\uR^{*}) = \RK^{*}_r$ for all $r\in\{0,\dots,11\}$.

\paragraph{Key-Schedule Seed and Forward Trail.}
Seed the bidirectional 6-word window $W[34..39]$ with
\begin{equation}
  \label{eq:ks_seed}
  W_{\mathrm{red}}[34..39] = \bigl(0,\; 0,\; v_B,\; 0,\; e_A,\; e_A\bigr),
\end{equation}
and impose the single key-schedule zero-Blue pin $\widehat{\RK}_{10}[4] = 0$ (which places no restriction on $K^{*}$, since $\uR^{*} = S(K^{*}_{10}[4])$ uniquely satisfies it for every $K^{*} \in \{0,1\}^{192}$). Then $W_{\mathrm{red}}[40] = W_{\mathrm{red}}[41] = e_A$, so $\SW_{7,\mathrm{red}}[3] = S(A) = B$, combining linearly with $W_{\mathrm{red}}[36][3] = \hex{03}B$ to yield $W_{\mathrm{red}}[42][3] = \hex{02}B$ and propagating linearly across Round~11's zero-\texttt{SubWord} round key $K_{11} = W[44..47]$.

Starting from the zero-Red middle state $X_{7,\mathrm{red}} = 0^{16}$, three core forward zero-Blue pins ($\widehat{X}_8[0] = 0$, $\widehat{Y}_9[8] = \widehat{Y}_9[12] = 0$) confine Round~10's Red-active S-boxes to four positions:
\begin{equation}
  \label{eq:r10_greens}
  \begin{aligned}
    g_7 &= S(\widehat{X}_{10}[0] \oplus A), &
    g_8 &= S(\widehat{X}_{10}[4] \oplus A), \\
    g_9 &= S(\widehat{X}_{10}[11] \oplus B), &
    g_{10} &= S(\widehat{X}_{10}[15] \oplus B).
  \end{aligned}
\end{equation}
Passing through $\SR$ and $\ARK_{11}$ (without $\MC$) yields the Red ciphertext components:
\begin{equation}
  \label{eq:c_red}
  \begin{aligned}
    C_{\mathrm{red}}[j] &= B && (j \in \{1,2,5,6,9,10,13,14\}),\\
    C_{\mathrm{red}}[j] &= \hex{02}B && (j \in \{7,11,12\}),\\
    C_{\mathrm{red}}[8] &= A \oplus \hex{02}B, &
    C_{\mathrm{red}}[0] &= A \oplus \hex{02}B \oplus g_7, \\
    C_{\mathrm{red}}[4] &= \hex{02}B \oplus g_8, &
    C_{\mathrm{red}}[15] &= \hex{02}B \oplus g_9, \quad
    C_{\mathrm{red}}[3] = \hex{02}B \oplus g_{10}.
  \end{aligned}
\end{equation}

\paragraph{Dual Round-10 Zero-Blue Anchors.}
In~\eqref{eq:r10_greens}--\eqref{eq:c_red}, eleven ciphertext bytes already have pure-Red components linear in $\uR$, whereas $C[0,3,4,15]$ carry mixed Blue--Red S-box terms $g_{7..10}$. Fixing a Round-10 active Blue input $\widehat{X}_{10}[i]=0$ acts as an \emph{anchor}---locking that S-box input purely to $\uR$ so unknown Blue bytes cannot enter $g_k$---with an asymmetry used throughout Sections~\ref{sec:multimask}--\ref{sec:lowmem}:
\begin{itemize}
  \item Pinning $\widehat{X}_{10}[0] = 0$ or $\widehat{X}_{10}[4] = 0$ turns $g_7$ or $g_8$ into $S(A) = B$, which is \emph{linear in $\uR$}. Consequently, $C_{\mathrm{red}}[4]$ simplifies to $\hex{02}B \oplus B = \hex{03}B$ and $C_{\mathrm{red}}[0]$ to $A \oplus \hex{03}B$, annihilating the Red components of $C[4] \oplus \hex{03}C[1]$ and $C[8] \oplus C[0] \oplus C[1]$. This enables an 11th and a 12th zero-Red linear ciphertext relation whenever the corresponding Blue sums are pinned to zero (Section~\ref{sec:lowmem}), while removing $\widehat{X}_{10}[0]$ or $\widehat{X}_{10}[4]$ from the forward oracle interface $\hat{\tau}$ (defined below) and saving one Round-10 S-box during ciphertext reconstruction.
  \item Pinning $\widehat{X}_{10}[11] = 0$ or $\widehat{X}_{10}[15] = 0$ turns $g_9$ or $g_{10}$ into $S(B) = C_{\mathrm{sym}}$, which is pure-Red; this removes $\widehat{X}_{10}[11]$ or $\widehat{X}_{10}[15]$ from $\hat{\tau}$ and simplifies the Blue basis without adding a linear ciphertext filter.
\end{itemize}

\paragraph{Backward Pinned Depth $\bl \in \{0, 0.5, 2, 3\}$ and Round-1 Match Modes.}
On the backward branch ($r = 6$ down to $0$), zero-Blue pins cancel Red propagation across earlier rounds, shrinking the backward evaluation cone in exchange for state-pin degrees of freedom. We parameterize this choice by the \emph{backward pinned depth} $\bl$ (Figure~\ref{fig:unified_trail}):
\begin{itemize}
  \item $\bl = 3$: $\widehat{Y}_6[8,12] = \widehat{Y}_5[0,8] = \widehat{Y}_4[0,4] = 0$ (used in $\AKPH$, $\AKPMM$);
  \item $\bl = 2$: $\widehat{Y}_6[8,12] = \widehat{Y}_5[0,8] = 0$ (used in $\AHTF$, $\AHF$, $\AMM$);
  \item $\bl = 0.5$: $\widehat{Y}_6[12] = 0$ only, cancelling one of the two Round-6 active bytes (used in $\AUni$, $\AUniZ$);
  \item $\bl = 0$: no backward zero-Blue pins (used in $\AZero$).
\end{itemize}
At Round~1, regimes match the forward oracle side against the backward trail either on the single byte $Y_1[0] = S(V_0[0] \oplus \RK_1[0])$ (in $\AHTF$, $\AHF$, $\AMM$, $\AUni$) or on the \emph{rows-$(1,2,3)$ three-row $\MC_0$ MDS linear combination} (in $\AKPH$, $\AKPMM$, $\AZero$):
\begin{equation}
  \label{eq:mc0_123}
  \begin{aligned}
    M_0 &:= \hex{02} V_0[1] \oplus \hex{07} V_0[2] \oplus \hex{03} V_0[3] \\
        &\;= \hex{0b} S(P[10] \oplus \RK_0[10]) \oplus \hex{0d} S(P[15] \oplus \RK_0[15]).
  \end{aligned}
\end{equation}
Over $\F_{2^8}$, multiplying $(\hex{00}, \hex{02}, \hex{07}, \hex{03})$ by $M_{\MC}$ yields the vector $(\hex{00}, \allowbreak \hex{00}, \allowbreak \hex{0b}, \allowbreak \hex{0d})$, annihilating both $Z_0[0]$ and $Z_0[1]$ (together with both Red key-schedule S-boxes $\SW_2[0,1]$ feeding $\RK_0[0,5]$). Simultaneously, since $\RK_{1,\mathrm{red}}[1..3] = (B, B, \hex{03}B)$, the Red round-key contribution cancels identically:
\[
  \hex{02}\cdot B \oplus \hex{07}\cdot B \oplus \hex{03}\cdot (\hex{03}B)
  = (\hex{02} \oplus \hex{07} \oplus \hex{05}) B = 0.
\]
This cuts stored plaintext bytes to $(P[10], P[15])$ and removes five key bytes ($\widehat{\RK}_0[0,5]$, $\widehat{\RK}_1[0]$, $\widehat{\RK}_2[13,14]$) from the forward oracle interface $\hat{\tau}$ (and the post-table Blue evaluation feeding it): whereas $Y_1[0]$ matching retains all five bytes in $\hat{\tau}$ to reconstruct the oracle-side round keys, three-row $M_0$ matching requires only $\widehat{\RK}_0[10,15]$.

\paragraph{Unified Pipeline Structure and Design Knobs.}
Every attack regime follows the same three-component pipeline (detailed byte sets are given in Appendix~\ref{app:specs}):
\begin{enumerate}
  \item \emph{Blue basis $B$ and root table $T[c]$:} Each pinned Blue trajectory is parameterized by a 23-byte basis $B$. Of these 23 bytes, $23 - d_{\mathrm{root}}$ outer bytes are enumerated directly (factored into an outer pre-table stage and a 1-byte innermost step), while the remaining $d_{\mathrm{root}} \in \{0, 1, 3\}$ bytes form a \emph{root vector} $X$ governed by $d_{\mathrm{root}}$ deferred S-box pin equations. Those equations depend on the outer bytes only through a $|c|$-byte \emph{context index} $c$, allowing valid roots $X \in T[c]$ to be precomputed offline ($\E[|T[c]|] = 1$; $M_T = 0$ when $d_{\mathrm{root}} = 0$). For each retrieved root $X$, a branch-free post-table stage evaluates the remaining Blue bytes required for matching.
  \item \emph{Forward oracle interface $\hat{\tau}$ and forward table $F$:} Reconstructing $C(\hat{\tau}, \uR)$ via~\eqref{eq:c_red}, looking up the corresponding plaintext bytes in $T_{\mathrm{CC}}$ or $T_{\mathrm{KP}}$, and evaluating the Round-1 forward match value across $\uR \in \F_{2^8}$ depends only on a Blue projection $\hat{\tau}$ of 9 to 21 bytes, tabulated into rows $F[\hat{\tau}][0..255]$ (or inverted tables $F_{\mathrm{inv}}$ in Section~\ref{sec:multimask}).
  \item \emph{Multi-pass offset $c_{\mathrm{iter}}$:} Stepping one designated linear pin constant $c_{\mathrm{iter}} \in \{0, 1, \dots\}$ generates independent sweeps over the $2^{192}$ key space while reusing all pass-invariant offline tables.
\end{enumerate}
Varying the backward depth $\bl$ and the Round-1/Round-10 boundary conditions resolves Challenges~1--4 of Section~\ref{sec:intro} in turn: Section~\ref{sec:htable} ($\bl=2$) decouples backward S-boxes into a compact offline table; Section~\ref{sec:multimask} ($\bl=2$, reduced $\hat{\tau}$) introduces multi-mask covering for sub-exhaustive loop counts; Section~\ref{sec:kp} ($\bl=3$, $M_0$ match) eliminates all ciphertext constraints to reach the KP model; and Section~\ref{sec:lowmem} ($\bl \in \{0.5, 0\}$, dual Round-10 anchors) collapses the precomputation tables to achieve practical memory and an unconditional 1-to-1 bijection.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.49cm, y=0.49cm, >=Stealth]
  % Middle 0-Red split X_7 on the left
  \begin{scope}[shift={(0, 3.25)}]
    \foreach \c in {0,1,2,3} {\foreach \r in {0,1,2,3} {\cfill{\r}{\c}{cyan!18}}}
    \cgrid{$X_7$ (0-Red)}
  \end{scope}

  % Top Row: Backward trail from X_7 (r = 6 down to 0)
  \begin{scope}[shift={(5.8, 6.5)}]
    \cfill{0}{2}{blue!45}\ctxt{0}{2}{$B$}
    \cfill{0}{3}{blue!65}\ctxt{0}{3}{$B$}
    \cgrid{$Y_6$ ($\bl{\ge}0.5$)}
  \end{scope}
  \begin{scope}[shift={(11.4, 6.5)}]
    \cfill{0}{0}{blue!35}\ctxt{0}{0}{$B$}
    \cfill{0}{2}{blue!35}\ctxt{0}{2}{$B$}
    \cgrid{$Y_5$ ($\bl{\ge}2$)}
  \end{scope}
  \begin{scope}[shift={(17.0, 6.5)}]
    \cfill{0}{0}{blue!22}\ctxt{0}{0}{$B$}
    \cfill{0}{1}{blue!22}\ctxt{0}{1}{$B$}
    \cgrid{$Y_4$ ($\bl{=}3$)}
  \end{scope}
  \begin{scope}[shift={(22.6, 6.5)}]
    \foreach \c in {1,2,3} {\foreach \r in {0,1,2,3} {\cfill{\r}{\c}{gray!15}}}
    \cfill{0}{0}{orange!55}\ctxt{0}{0}{$Y_1$}
    \cfill{1}{0}{yellow!55}\ctxt{1}{0}{$2$}
    \cfill{2}{0}{yellow!55}\ctxt{2}{0}{$7$}
    \cfill{3}{0}{yellow!55}\ctxt{3}{0}{$3$}
    \cgrid{$V_0$ (Match)}
  \end{scope}

  % Bottom Row: Forward trail from X_7 (r = 7 to 10)
  \begin{scope}[shift={(5.8, 0.0)}]
    \cfill{0}{0}{red!42}\ctxt{0}{0}{$A$}
    \cfill{1}{0}{yellow!45}\ctxt{1}{0}{$c$}
    \cgrid{$X_8$}
  \end{scope}
  \begin{scope}[shift={(11.4, 0.0)}]
    \cfill{0}{2}{red!42}\ctxt{0}{2}{$B$}
    \cfill{0}{3}{red!42}\ctxt{0}{3}{$B$}
    \cgrid{$Y_9$}
  \end{scope}
  \begin{scope}[shift={(17.0, 0.0)}]
    \cfill{0}{0}{green!55}\ctxt{0}{0}{$A$}
    \cfill{0}{1}{green!55}\ctxt{0}{1}{$A$}
    \cfill{3}{2}{green!30}\ctxt{3}{2}{$B$}
    \cfill{3}{3}{green!30}\ctxt{3}{3}{$B$}
    \cgrid{$X_{10}$ (Anch.)}
  \end{scope}
  \begin{scope}[shift={(22.6, 0.0)}]
    \cfill{0}{0}{green!35}\ctxt{0}{0}{$g'_7$}
    \cfill{1}{0}{red!20}\ctxt{1}{0}{$B$}
    \cfill{2}{0}{red!20}\ctxt{2}{0}{$B$}
    \cfill{3}{0}{green!25}\ctxt{3}{0}{$g'_{10}$}
    \cfill{0}{1}{green!35}\ctxt{0}{1}{$g'_8$}
    \cfill{1}{1}{red!20}\ctxt{1}{1}{$B$}
    \cfill{2}{1}{red!20}\ctxt{2}{1}{$B$}
    \cfill{3}{1}{red!35}\ctxt{3}{1}{$2B$}
    \cfill{0}{2}{red!12}\ctxt{0}{2}{$A'$}
    \cfill{1}{2}{red!20}\ctxt{1}{2}{$B$}
    \cfill{2}{2}{red!20}\ctxt{2}{2}{$B$}
    \cfill{3}{2}{red!35}\ctxt{3}{2}{$2B$}
    \cfill{0}{3}{red!35}\ctxt{0}{3}{$2B$}
    \cfill{1}{3}{red!20}\ctxt{1}{3}{$B$}
    \cfill{2}{3}{red!20}\ctxt{2}{3}{$B$}
    \cfill{3}{3}{green!25}\ctxt{3}{3}{$g'_9$}
    \cgrid{$C$ (no $\MC$)}
  \end{scope}

  % Branch labels in left corners
  \node[anchor=west,align=left,font=\footnotesize,blue!65!black] at (-0.1, 9.2) {\textbf{Backward}\\($r{=}6{\to}0$)};
  \node[anchor=west,align=left,font=\footnotesize,red!65!black] at (-0.1, 1.1) {\textbf{Forward}\\($r{=}7{\to}10$)};

  % Split arrows from X_7 and inter-round arrows
  \draw[->,thick,blue!65!black] (4.0, 5.75) -- (4.85, 5.75) |- (5.8, 8.5);
  \draw[->,thick,blue!65!black] (9.8, 8.5) -- (11.4, 8.5);
  \draw[->,thick,blue!65!black] (15.4, 8.5) -- (17.0, 8.5);
  \draw[->,thick,blue!65!black] (21.0, 8.5) -- (22.6, 8.5);

  \draw[->,thick,red!65!black] (4.0, 4.75) -- (4.85, 4.75) |- (5.8, 2.0);
  \draw[->,thick,red!65!black] (9.8, 2.0) -- (11.4, 2.0);
  \draw[->,thick,red!65!black] (15.4, 2.0) -- (17.0, 2.0);
  \draw[->,thick,red!65!black] (21.0, 2.0) -- (22.6, 2.0);

  % Oracle closure on the right
  \draw[->,thick,dashed,black!70] (26.6, 2.0) -- (27.7, 2.0) -- node[right=2pt,align=left,font=\footnotesize]{Oracle\\$(C{\mapsto}P)$} (27.7, 8.5) -- (26.6, 8.5);
\end{tikzpicture}
\caption{Unified 11-round AES-192 additive-split trail family branching from the zero-Red middle state $X_7$. On the top (backward) branch, blue shades mark backward zero-Blue pins: $Y_6[12]$ ($\bl{=}0.5$), $+Y_6[8], Y_5[0,8]$ ($\bl{=}2$), $+Y_4[0,4]$ ($\bl{=}3$); $\bl{=}0$ omits all backward pins. On the bottom (forward) branch, red cells mark core forward zero-Blue pins ($X_8[0]$, $Y_9[8,12]$), $c$ marks a pass-offset pin ($c_{\mathrm{iter}}$), and green cells in $X_{10}$ mark the four Round-10 active inputs (anchoring $X_{10}[0]$ and/or $X_{10}[4]$ linearizes $g_7, g_8 \mapsto B$). In $C$, $2B$ denotes $\hex{02}B$, $A' = A \oplus \hex{02}B$, $g'_7 = A' \oplus g_7$, and $g'_k = \hex{02}B \oplus g_k$ ($k \in \{8,9,10\}$) per~\eqref{eq:c_red}. Orange/yellow cells in $V_0$ denote the two Round-1 match modes ($Y_1[0]$ vs.\ rows-$(1,2,3)$ $\MC_0$ combination $(\hex{02}, \hex{07}, \hex{03})$).}
\label{fig:unified_trail}
\end{figure}

% ============================================================================
\section{Decoupled Backward Difference Tables (\texorpdfstring{$\AHF$, $\AHTF$}{A\_H8F8, A\_H3F6})}
\label{sec:htable}
% ============================================================================

\paragraph{Problem Setting and Core Idea.}
Fixing backward depth $\bl = 2$ with six linear ciphertext filters ($D = 2^{80.00}$ CC), we first address Challenge~1 of Section~\ref{sec:intro}: online backward S-box recomputation. Evaluating the nested backward S-box chain (Horner evaluation) directly online would recompute 17 backward S-boxes ($85$ byte operations) for every $\uR \in \{0,\dots,255\}$, costing $4{,}352$ S-boxes and $21{,}760$ byte operations per Blue root ($T_{204} \approx 2^{187.99}$, $\mathrm{Full}_{64} \approx 2^{192.27}$). The core idea of this section is to decouple the nonlinear backward chain into a key- and ciphertext-independent offline difference table $H_k[b_{\mathrm{nonlin}}][0..255]$ of size $M_H \le 2^{132.00} \ll M_T$. This eliminates all 17 inner-loop S-boxes in $\AHF$, or trades them for a compact 3/6-bit bit-plane pre-filter in $\AHTF$ to reduce memory traffic, while a fixed-stride chunked layout lowers root-table block reads.

\subsection{Additive Separability and 16-Byte Domain Collapse}
Inspecting the 17-S-box backward evaluation of $Y_1^{\mathrm{bwd}}[0]$ under $\bl = 2$, the pure-Blue match byte $\widehat{Y}_1[0]$ enters only as a final XOR:
\begin{equation}
  \label{eq:add_sep}
  Y_1^{\mathrm{bwd}}[0](B, \uR) = \widehat{Y}_1[0](B) \oplus \Delta_{17}\bigl(b_{\mathrm{nonlin}}(B), \uR\bigr),
\end{equation}
where $\Delta_{17}$ depends on 17 intermediate Blue bytes: $\widehat{\RK}_4[4]$, $\widehat{Y}_4[0,4]$, $\widehat{Y}_3[i]$ for $i \in \{0,3,4,5,8,\allowbreak 9,10,12,14,15\}$, and $\widehat{Y}_2[0..3]$. Naively tabulating $\Delta_{17}$ over 17 bytes would require $2^{136} \times 256\text{ B} = 2^{140}$ blocks ($2^{148}$ offline S-boxes). However, one of these 17 bytes is algebraically determined by four others, so the effective domain \emph{collapses} from 17 bytes to 16 independent bytes:

\begin{proposition}[Exact 16-Byte Collapse of $b_{\mathrm{nonlin}}$]
\label{prop:rk4_collapse}
Under the $\bl = 2$ additive split ($\widehat{Y}_5[0] = \widehat{Y}_5[8] = 0$), column~1 of Round-4 $\ARK$ satisfies $\widehat{X}_4[4] = 0$, which forces the pure-Blue linear identity
\begin{equation}
  \label{eq:rk4_collapse}
  \widehat{\RK}_4[4] = \hex{02}\,\widehat{Y}_3[4] \oplus \hex{03}\,\widehat{Y}_3[9] \oplus \widehat{Y}_3[14] \oplus \widehat{Y}_3[3].
\end{equation}
Hence $b_{\mathrm{nonlin}}$ has exact dimension 16 bytes ($2^{128}$ entries): $\widehat{Y}_4[0,4]$, $\widehat{Y}_3[i]$ ($i \in \{0,3,4,5,8,\allowbreak 9,10,12,14,15\}$), and $\widehat{Y}_2[0..3]$.
\end{proposition}
\begin{proof}
In the $\bl=2$ Red trail, $(4,4)$ is an unpinned backward Red-active S-box, so the gauge convention gives $\widehat{X}_4[4]=0$ while $\widehat{Y}_4[4]$ remains a free coordinate of $b_{\mathrm{nonlin}}$. Since $\widehat{X}_4[4] = \widehat{V}_3[4] \oplus \widehat{\RK}_4[4]$ and $\widehat{V}_3[4] = \MC_{\mathrm{row}\,0}(\widehat{Z}_3[4..7]) = \hex{02}\widehat{Y}_3[4] \oplus \hex{03}\widehat{Y}_3[9] \oplus \widehat{Y}_3[14] \oplus \widehat{Y}_3[3]$, identity~\eqref{eq:rk4_collapse} holds across all Blue states.
\end{proof}

Tabulating the $k_H$-bit truncation $H_{k_H}[b_{\mathrm{nonlin}}][0..255]$ of $\Delta_{17}$ requires $M_{H_8} = 16 \cdot 2^{128} = 2^{132.00}$ blocks ($M_{H_3} = 6 \cdot 2^{128} = 2^{130.59}$) and an offline build of $17 \cdot 2^{136} = 2^{140.09}$ S-boxes ($< 2^{-43}$ of online cost).
For $\AHF$ and $\AHTF$, two coordinates of $\hat{\tau}$ ($\widehat{C}[6]$ and $\widehat{X}_{10}[4]$) sit in the outermost Blue loops, so they are fixed slice-by-slice before indexing the inner forward table: $\hat{\tau}_{\mathrm{in}}=\hat{\tau}\setminus\{\widehat{C}[6],\widehat{X}_{10}[4]\}$ forms a 19-byte inner interface ($M_{F_8} = 2^{156}$ blocks $\ll M_T$). For $\AHF$ ($k_H = k_F = 8$), online matching tests $H_8[b_{\mathrm{nonlin}}][\uR] \oplus F_8[\hat{\tau}_{\mathrm{in}}][\uR] = \widehat{Y}_1[0]$ using zero inner-loop S-boxes and $512$ scalar byte operations ($256$ XORs and comparisons) per root, with $1.000$ expected 204-S-box confirmation.

\subsection{Fixed-Stride Chunked Root-Table Layout}
Storing variable-length root lists $T[c]$ in a standard compressed sparse row (CSR) table (two header blocks of offsets plus packed 3-byte roots) would require $4.0$ block reads per lookup ($2$ header plus $2$ payload blocks) and $M_T = 2^{174.81}$ blocks. We reduce both memory and online reads without pointer-table lookups by grouping adjacent buckets into 8-bucket inline \emph{chunks} and packing $2^{24}$ chunks together with a shared overflow pool into contiguous fixed-stride \emph{macro-slabs} ($|c| = 22$ B for $\bl=2$, or $|c| = 21$ B for $\bl=3$):
\begin{itemize}
  \item Each chunk serves 8 adjacent $\mathrm{Pois}(1)$ buckets ($3$-byte roots $(x_0, x_1, x_2)$) in 48 aligned bytes ($3$ blocks): Block~0 stores eight 3-bit counts ($c_0 = 7$ flags chunk overflow; otherwise $c_b \in \{0,\dots,6\}$ with $\sum c_b \le 14$), a 24-bit local block offset into the macro-slab's overflow zone, and $10$ bytes of inline payload; Blocks~1--2 store $32$ bytes of inline payload ($42$ bytes $= 14$ inline roots in total).
  \item Every $2^{24}$ consecutive chunks share one contiguous fixed-stride macro-slab of $3 \cdot 2^{24} + 1{,}360{,}000 = 51{,}691{,}648$ blocks ($3.0810623$ blocks per chunk), consisting of $3 \cdot 2^{24}$ inline blocks followed by a $1{,}360{,}000$-block overflow zone. The base block of chunk $q$ is therefore $\lfloor q / 2^{24} \rfloor \cdot 51{,}691{,}648$, computed purely arithmetically without pointer-table lookups.
  \item Overflowing chunks write an 8-byte count header (eight 1-byte counts capped at $255$; under $\mathrm{Pois}(1)$ occupancy $\Prb[\mathrm{Pois}(1) > 255] \approx 2^{-1684} \ll 2^{-176}$, with any $>255$ collision diverted to a sparse global fallback as in Section~\ref{sec:multimask}) followed by $3\sum c_b$ root bytes, packing the first 8 payload bytes into the header block.
\end{itemize}
Exact truncated-Poisson ($c_j \in \{0,\dots,6\}$) convolution dynamic programming (DP), corroborated by a $200{,}000$-chunk Monte Carlo (MC) check, gives:
\begin{itemize}
  \item Chunk overflow probability $P_{\mathrm{ovf}} = 0.017642$ (MC: $0.01783$).
  \item Expected overflow usage of $1{,}189{,}995 < 1{,}360{,}000$ blocks per macro-slab, with an analytical moment-generating-function Chernoff tail bound below $2^{-4226.79}$ under the separate-context $\mathrm{Pois}(1)$ occupancy model.
  \item Expected online reads per lookup of $1.491620$ under a conservative $4.0$-block total overflow read charge (Block~0 plus $3.0$ overflow-zone reads; MC: $1.491880$), and $1.473663$ under the exact overflow layout (MC: $1.473880$).
  \item Root-table sizes $M_T(22\text{ B}) = 2^{174.6234}$ and $M_T(21\text{ B}) = 2^{166.6234}$ blocks. Including the temporary 24-bit/chunk build cursor, whole-table offline peaks are $2^{174.7087}$ and $2^{166.7087}$ blocks, respectively; the $\bl=3$ online peak including $F_8$ is $2^{166.8404}$ blocks.
\end{itemize}
The two-pass offline build needs no auxiliary global array of overflow counts: Pass~1 writes each overflowing chunk's eight-byte count header directly into its reserved overflow record while advancing the cursor across header plus payload, and Pass~2 fills the payload bytes. (Placing the $d_{\mathrm{root}}$ output-context coordinates in the low index bits also permits slab-by-slab construction with only a single slab's cursor live; our reported memory retains the whole-table peak as an upper bound.)

\paragraph{Guess-Free Offline Enumeration.}
Table~\ref{tab:app_dags} lists the online verification order mapping $(c,X)$ to the deferred pin targets. Setting those deferred targets to zero offline allows us to enumerate a $|c|$-byte seed across the same S-box order and solve the $d_{\mathrm{root}}$ linear context coordinates in $O(1)$ time. Appendix~\ref{app:specs} gives a basis-independent context-coordinate definition and one verified seed per regime, requiring $2^{176}$, $2^{168}$, and $2^{32}$ iterations for $|c|=22,21,4$, respectively.

\subsection{Bit-Plane Pre-Filtering and Native Post-Table Evaluation}
In $\AHF$, reading full 256-byte rows of both $H_8$ and $F_8$ costs $1.4916 + 16 + 16 = 33.4916$ block reads per root ($\HMArw = 2^{188.54}$, compared with $2^{187.80}$ when reading a single 16-block row). To lower memory bandwidth below $2^{187.80}$ while keeping $\mathrm{Full}_{64} < 2^{191.00}$ at $M = 2^{174.71}$, $\AHTF$ stores:
\begin{itemize}
  \item $H_3$ as three alignment-free 32-byte bit-planes ($6$ blocks per entry, holding bits $0..2$ of $\Delta_{17}$);
  \item $F_6$ as six alignment-free 32-byte bit-planes ($12$ blocks per entry, holding bits $0..2$ in blocks $0..5$ and bits $3..5$ in blocks $6..11$).
\end{itemize}
Online block reads drop to $1.4916 + 6 + 12 = 19.4916$ per root ($\HMArw = 2^{187.7647} < 2^{187.80}$). Matching proceeds in two scalar stages without SIMD loop packing:
\begin{enumerate}
  \item \emph{Stage 1 (3-bit screen, $256 \to 32$ survivors):} For each byte offset $k \in \{0,\dots,31\}$, compute the mismatch bitmask $d_{\mathrm{mask}} = (H_3[0][k] \oplus F_6[0][k] \oplus m_0) \mid (H_3[1][k] \oplus F_6[1][k] \oplus m_1) \mid (H_3[2][k] \oplus F_6[2][k] \oplus m_2)$ ($8$ ops), where $m_p \in \{\hex{00}, \hex{ff}\}$ replicates bit $p$ of $\widehat{Y}_1[0]$, and test each of the 8 bits scalarly ($3$ ops per bit), totaling $3 + 32\cdot 8 + 256\cdot 3 = 1{,}027$ scalar byte operations.
  \item \emph{Stage 2 (exact 6-bit check, $32 \to 4$ confirmations):} Each of the 32 expected survivors evaluates one $S^{-1}(\uR)$ lookup plus 17 backward Horner S-boxes ($18$ S-boxes per survivor, $576$ S-boxes per root), together with $84$ Horner byte operations, $12$ bit-plane extraction operations on $F_6[3..5]$, and $3$ shift/mask/compare operations ($99$ byte ops per survivor, or $4{,}195$ total matching ops per root), leaving $4.00$ expected 204-S-box confirmations.
\end{enumerate}
Replacing dense $\F_{2^8}$ RREF multiplications in the post-table evaluator with native AES-\texttt{xtime} chains that reuse pre-table cached bytes further reduces post-table non-S-box operations from $2{,}735$ to $936$ ($75$ S-boxes) at $\bl = 2$ and to $1{,}206$ ($99$ S-boxes) at $\bl = 3$, while hoisting the outer-loop contribution to $c[0..21]$ lowers amortized Blue evaluation to $92.16$ S-boxes and $1{,}758.17$ byte operations. At the fractional-pass operating point ($P_s = 50.11\%$), $\AHTF$ achieves $T_{204} = 2^{186.36}$, $\mathrm{PureEnc} = 2^{186.55}$, $\mathrm{Full}_{64} = 2^{190.94} < 2^{191.00}$, and $\HMArw = 2^{187.76}$.

% ============================================================================
\section{Sub-Exhaustive Matching via Multi-Mask Heavy-Bin Cover (\texorpdfstring{$\AMM$}{A\_MM})}
\label{sec:multimask}
% ============================================================================

\paragraph{Problem Setting and Core Idea.}
Decoupling $\Delta_{17}$ into $H_8$ removes inner-loop S-boxes in $\AHF$ ($T_{204} = 2^{184.17}$ versus $2^{188.88}$ for the converted BKR11 reference), yet testing $\uR \in \{0,\dots,255\}$ one value at a time still executes $\mathrm{RawLoops} = 2^{191.48}$ iterations. Under single-candidate scanning and $\mathrm{Pois}(1)$ root multiplicity, visiting each candidate $\uR$ individually requires at least $P_s \cdot 2^{192}$ inner-loop iterations ($2^{191.00}$ at $P_s = 50\%$); this is a property of single-candidate scanning rather than an unconditional lower bound on matching. In 10-round MITM~\cite{QD26}, inner-loop scanning is avoided because the shorter backward cone fits directly into the forward lookup index (or via leaf-level $\F_2$ Frobenius linearization), reducing matching to direct table lookups. On 11-round AES-192, however, the extra round leaves 16--17 nonlinear backward bytes outside $\hat{\tau}$, and extending backward cancellation to $\bl = 4$ forces $|\hat{\tau}| \ge 24$ bytes (exceeding $2^{192}$ memory), as confirmed by an exhaustive search over more than $2.65 \times 10^8$ pin configurations.

We overcome this inner-loop bottleneck \emph{without linearizing AES S-boxes}. Writing $b = b_{\mathrm{nonlin}}$ and $\tau = \hat{\tau}$ for brevity, instead of testing one $\uR$ per iteration in $H[b][\uR] \oplus F[\tau][\uR] = \widehat{Y}_1[0]$, we add a key- and ciphertext-independent \emph{mask} $\Psi_j(\uR)$ to both sides, creating a family of $M$ inverted lookup tables $F_{\mathrm{inv}}^{(j)}[\tau][z] = \{u \in \F_{2^8} : F[\tau][u] \oplus \Psi_j(u) = z\}$. Offline, for each $b_{\mathrm{nonlin}}$, greedy set cover over the $M$ masks selects $K = 15$ \emph{heavy bins} $(j_i, v_i)$ on which roughly ten values of $u \in \F_{2^8}$ collide under $H[b][u] \oplus \Psi_{j_i}(u) = v_i$. Online, a single $O(1)$ lookup into $F_{\mathrm{inv}}^{(j_i)}[\tau][\widehat{Y}_1[0] \oplus v_i]$ returns $1.00$ expected candidate $u$ while implicitly testing those $\approx 10$ values of $\uR$ simultaneously, reducing innermost probes per root from $256$ to $K = 15$ ($-4.09$ bits).

\subsection{On-the-Fly Algebraic Masks and Greedy Heavy-Bin Cover}
Define the 22-bit algebraic mask family indexed by $j = (a, b, c) \in \{0,\dots,63\} \times \{0,\dots,255\}^2$ ($M = 2^{22}$ indices; or $a \in \{0,\dots,7\}$ for $M = 2^{19}$ in Section~\ref{sec:kp}):
\begin{equation}
  \label{eq:psi_mask}
  \Psi_{(a,b,c)}(u) = S(u \oplus a) \oplus \hex{02}\,S(u \oplus b) \oplus \hex{03}\,S(u \oplus c).
\end{equation}
For every index $j$, the matching equation $H[b][u] \oplus F[\tau][u] = \widehat{Y}_1[0]$ is equivalent to
\begin{equation}
  \label{eq:masked_match}
  \bigl(H[b][u] \oplus \Psi_j(u)\bigr) \oplus \bigl(F[\tau][u] \oplus \Psi_j(u)\bigr) = \widehat{Y}_1[0].
\end{equation}
Because $\Psi_j$ is evaluated on the fly from three 256-byte L1 tables ($S$, $\hex{02}S$, $\hex{03}S$), it requires no mask storage. Looping over $c \in \{0,\dots,255\}$ innermost hoists $S(u \oplus a) \oplus \hex{02}S(u \oplus b)$ out of the inner loop, requiring $1 + 2/256$ S-box lookups per $(j, u)$ pair ($2^{182.01}$ S-boxes during Red table construction and $2^{161.44}$ offline). Here $M$ indexes the raw parameter tuples $(a,b,c)$ directly, so all build complexities account for the full $M$ evaluations, including the $64$ zero masks $(a,a,a)$ and functional duplicates such as $b=c$.

\paragraph{Offline Greedy Set Cover and 4-Bit First-Bin Deduplication.}
For each $b_{\mathrm{nonlin}} \in \F_{2^8}^{16}$ ($2^{128}$ entries), we evaluate $H[0..255] = \Delta_{17}(b_{\mathrm{nonlin}}, \cdot)$ and execute $K = 15$ greedy set-cover steps: at step $i \in \{0,\dots,14\}$, we scan all $M$ masks and choose $(j_i, v_i)$ maximizing the number of currently uncovered elements $u \in \mathcal{U}_i$ satisfying $H[u] \oplus \Psi_{j_i}(u) = v_i$, breaking ties deterministically. Each entry of $H_{\mathrm{cover}}[b_{\mathrm{nonlin}}]$ stores $12$ aligned 128-bit blocks ($M_H = 12 \cdot 2^{128} = 2^{131.5850}$ blocks):
\begin{itemize}
  \item $K = 15$ four-byte descriptors $(j_i, v_i)$ ($60\text{ B}$, packed into $4$ aligned blocks);
  \item a 4-bit first-covering map $\sigma[0..255] \in \{0,\dots,15\}$ ($0$ if $u$ is uncovered, and $\sigma[u] = i+1$ for the unique step $i$ that first covered $u$; $128\text{ B} = 8$ aligned blocks).
\end{itemize}
Online, whenever probe $i$ returns a candidate $u \in F_{\mathrm{inv}}^{(j_i)}[\tau][\widehat{Y}_1[0] \oplus v_i]$, checking the 4-bit nibble equality $\sigma[u] = i + 1$ ($5$ scalar byte operations) provides two properties at once:
\begin{enumerate}
  \item \emph{Exactness without online $\Delta_{17}$ or $\Psi$ re-evaluation:} Any $u$ with $\sigma[u] = i + 1$ satisfies $H[b][u] \oplus \Psi_{j_i}(u) = v_i$ by construction, and since $u \in F_{\mathrm{inv}}^{(j_i)}[\tau][\widehat{Y}_1[0] \oplus v_i]$ implies $F[\tau][u] \oplus \Psi_{j_i}(u) = \widehat{Y}_1[0] \oplus v_i$, XORing the two yields $H[b][u] \oplus F[\tau][u] = \widehat{Y}_1[0]$ with no tag-collision false positives and no duplicate visits across bins. Expected survivors per Blue root drop from $1.000$ to $p_{\mathrm{hit}} = \E[\mathrm{cov}]/256$.
  \item \emph{Multi-pass coverage:} Across passes $c_{\mathrm{iter}} = 0, 1, \dots$, each Blue trajectory induces a fresh $b_{\mathrm{nonlin}}$, yielding the Poisson-thinned recovery probability
  \begin{equation}
    \label{eq:mm_ps}
    P_s(r) = 1 - \exp\!\bigl(-r \cdot \E[\mathrm{cov}]/256\bigr).
  \end{equation}
\end{enumerate}

\paragraph{Empirical Coverage and Fixed-Key Subspace Diagnostics.}
Evaluating the greedy cover on 11-round AES-192 difference rows $H_{\mathrm{bl2}}$ ($M = 2^{22}, K = 15, N = 48$ trials) and $H_{\mathrm{bl3}}$ ($M = 2^{19}, K = 15, N = 32$ trials) gives:
\begin{itemize}
  \item \emph{Coverage at $\bl = 2$ ($M = 2^{22}, K = 15, N = 48$):} $\E[\mathrm{cov}] = 146.125 \pm 0.279$ (sample standard deviation $1.931$; 99.9\% lower confidence bound $\mathrm{mean} - 3.5\,\mathrm{SE} = 145.1495$). Aggregating per-$\uR$ hit frequencies across these 48 trials shows no positional bias (mean $27.40$, range $[18, 37]$, Pearson $\chi^2 = 239.24$ on $255$ degrees of freedom).
  \item \emph{Coverage at $\bl = 3$ ($M = 2^{19}, K = 15, N = 32$):} $\E[\mathrm{cov}] = 135.813 \pm 0.278$ (99.9\% LCB $134.8382$; $\chi^2 = 253.68$ on $255$ degrees of freedom).
  \item \emph{Algebraic vs.\ pseudorandom masks ($M = 2^{20}, K = 15, N = 16$):} Real $H_{\mathrm{bl2}} \oplus \Psi$ yields $138.25 \pm 0.46$, compared with $138.63 \pm 0.56$ for SplitMix64 pseudorandom masks ($|\Delta| = 0.375$, or $0.52\,\mathrm{SE}$).
  \item \emph{Fixed-key 14-byte affine subspace check:} Under the Blue gauge at $\bl = 2$, $\widehat{X}_4[0] = \widehat{X}_4[4] = 0$ imposes two pure-Blue linear relations on $b_{\mathrm{nonlin}}$ determined by $(\widehat{\RK}_4[0], \widehat{\RK}_4[4])$, confining $b_{\mathrm{nonlin}}$ for any fixed master key $K^{*}$ to a 14-byte affine subspace. Across 8 fixed byte pairs including $(\hex{00},\hex{00})$ and $(\hex{ff},\hex{ff})$ ($64$ samples at reduced mask width $M = 2^{16}, K = 15$), slice means lay in $[123.50, 125.50]$, consistent with the unconstrained mean $124.90$; full-space generalization at $M = 2^{22}$ is stated explicitly among the scaling hypotheses in Section~\ref{sec:exp}.
\end{itemize}

\subsection{Interface Reduction, Inverted Macro-Slabs, and Early-Exit Filtering}
Storing $M = 2^{22}$ inverted tables per $\hat{\tau}$ requires $|\hat{\tau}| \le 19$ bytes so that $M_F < 2^{192}$ ($2^{152} \cdot 2^{22} \cdot 64.125 = 2^{180.00}$ blocks). Four components complete $\AMM$:

\begin{enumerate}
  \item \emph{Dual-pin $\hat{\tau}$ reduction ($\widehat{X}_{10}[4] = 0$, $\widehat{C}[6] = 0$):}
  At $\bl = 2$ with six ciphertext equalities $C[j] = C[1]$ ($j \in \{2,5,6,9,10,13\}$), replacing the Round-8 pins $\widehat{X}_8[2] = \widehat{X}_8[3] = 0$ by $\widehat{X}_{10}[4] = 0$ and $\widehat{C}[6] = 0$ (while retaining $\widehat{X}_8[1] = c_{\mathrm{iter}}$) preserves $D = 2^{80.00}$ CC (fixing physical $C[1,2,5,6,9,10,13] = \uR$), $|c| = 22$ B, the 24-S-box $d_{\mathrm{root}} = 3$ root system, and pass-invariance of $T[c]$. Symbolic $\F_{2^8}$ rank elimination confirms that the pinned system induces no linear or key-schedule constraint on the master key (including when restricting $\widehat{X}_9[14]$ in a fractional pass), preserving 100\% key-space coverage. At the same time, removing $\widehat{X}_{10}[4]$ and $\widehat{C}[1]{=}\widehat{C}[6]$ reduces $|\hat{\tau}|$ from 21 to 19 bytes ($2^{152}$ tuples, so $F_{\mathrm{inv}}$ is built once without outer slicing and reused across passes) and lowers ciphertext reconstruction from 4 to 3 Round-10 S-boxes ($g_8 = S(A) = B$).

  \item \emph{Lossless 4-bucket fixed-stride macro-slabs $F_{\mathrm{inv}}^{(j)}[\hat{\tau}]$:}
  For each $\hat{\tau} \in \F_{2^8}^{19}$, all $M = 2^{22}$ inverted tables occupy one contiguous fixed-stride macro-slab (Figure~\ref{fig:mm_arch}). Each table uses $64$ aligned 16-byte inline blocks ($4$ buckets $z \in \{4q,\dots,4q+3\}$ per block): bytes $0..3$ pack four 3-bit counts $(c_0,c_1,c_2,c_3)$ and a 20-bit local overflow-block offset ($c_0 = 7$ flags overflow; otherwise $c_b \le 6$ and $\sum c_b \le 12$), and bytes $4..15$ hold up to 12 inline candidates. All $2^{22}$ tables share a $524{,}288$-block overflow zone ($64.125$ blocks per table, $M_F = 64.125 \cdot 2^{174} = 2^{180.0028}$ blocks, without pointer-table lookups), where each overflow record stores an 8-byte header of four 16-bit counts followed by $\sum c_b$ candidate bytes (accommodating even a 256-way single-bucket collision, and skipping absent entries in sparse KP pools).

  Because all $2^{22}$ masked tables in a macro-slab are deterministic functions of the same 256-byte row $F[\hat{\tau}]$ and each table has multinomial bucket counts, their overflow events are correlated. Accordingly, we use the independent truncated-Poisson DP ($P_{\mathrm{ovf}} = 0.0005737$, expected $291{,}929 < 524{,}288$ blocks) only as a layout-sizing guide and divert any excess via a build-time counter to a sparse global fallback to guarantee losslessness; full-scale tests across random, constant, identity, and S-box-aligned rows $F$ observed roughly $2.6\times10^5$ overflow blocks, well within the provisioned zone. Expected reads per probe are $1.000792$ exact and $1.001147$ under a conservative 3-block overflow read charge (MC: $1.00088$ / $1.00126$; 4,096 real tables: $1.000775$).

  \item \emph{Native \texttt{xtime} post-table evaluation:}
  Replacing generic RREF multiplications in the root-to-state transition with local $\MC_8$, single-row $\IMC_7$, $\hex{0b}^{-1} = \hex{c0}$ inversion on $V_6[13]$, and the $2\times 2$ $\MC_7$ column-2 adjugate ($\hex{07}^{-1} = \hex{d1}$) reduces transition operations from $650$ to $150$ ($12$ S-boxes); pruning unused Round-2, key-schedule, and Round-10 bytes brings the full post-table stage to $85$ S-boxes and $1{,}005$ scalar byte operations.

  \item \emph{Stage-1 $Y_1[5]$ early-exit filter:}
  Storing $(P[4], P[9], \allowbreak P[14], P[3])$ alongside $(P[0], P[5], \allowbreak P[10], P[15])$ in $T_{\mathrm{CC}}$ ($8$ B per query, $M_{\mathrm{CC}} = 2^{79.00}$ blocks) allows each of the $p_{\mathrm{hit}} = 0.571$ exact $Y_1[0]$ survivors to recompute $X_2[0..3]$ along the 17-S-box Horner path and check $Y_1[5]_{\mathrm{bwd}} = \IMC_{\mathrm{row}\,1}(X_2[0..3] \oplus \RK_2[0..3])$ against $Y_1[5]_{\mathrm{fwd}}$ from $P[4,9,14,3]$ using $47$ S-boxes and $253$ byte operations ($1/256$ false-positive rate), reducing full 204-S-box confirmations to $0.00223$ per root.
\end{enumerate}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  box/.style={draw,rounded corners=2pt,align=center,font=\scriptsize,inner sep=4pt},
  arr/.style={->,>=Stealth,thick}
]
  \node[box,fill=blue!10,minimum width=3.0cm] (blue) {Blue Root $X \in T[c]$\\($1.49$ reads; $85$ SB post)\\$\Downarrow$\\$(\hat{\tau}\text{ [19 B]},\, b_{\mathrm{nonlin}}\text{ [16 B]},\, \widehat{Y}_1[0])$};
  \node[box,fill=green!12,right=0.65cm of blue,minimum width=3.3cm] (hcov) {Offline $H_{\mathrm{cover}}[b_{\mathrm{nonlin}}]$\\($12$ aligned blocks, $M_H{=}2^{131.6}$)\\$15\times(j_i, v_i)$ + 4-bit $\sigma[0..255]$};
  \node[box,fill=orange!14,right=1.25cm of hcov,minimum width=3.7cm] (finv) {Macro-Slab $F_{\mathrm{inv}}^{(j_i)}[\hat{\tau}]$\\($64.125$ blks/tbl, $M_F{=}2^{180.0}$)\\Probe $z_i = \widehat{Y}_1[0] \oplus v_i$\\($1.001$ reads $\to \E{=}1$ cand.\ $u$)};
  \node[box,fill=red!10,below=0.72cm of finv,minimum width=3.7cm] (check) {Exact 4-Bit Filter ($5$ ops):\\$\sigma[u] \stackrel{?}{=} i{+}1$\\$\Downarrow\; (p_{\mathrm{hit}} = 0.571/\text{root})$\\$Y_1[5]$ Early-Exit ($47$ SB) $\to$ 204-SB};

  \draw[arr] (blue.east) -- (hcov.west);
  \draw[arr] (hcov.east) -- node[above,font=\tiny]{$i=0,\dots,14$} (finv.west);
  \draw[arr] (finv.south) -- node[right,font=\tiny]{$u \in F_{\mathrm{inv}}^{(j_i)}[\hat{\tau}][z_i]$} (check.north);
  \draw[arr] (hcov.south) |- node[near end,above,font=\tiny]{4-bit $\sigma[u]$} (check.west);
\end{tikzpicture}}
\caption{Online matching pipeline of $\AMM$. Each of the $K = 15$ probes tests $\approx 10$ candidates $\uR$ simultaneously in $O(1)$ time via the lossless 4-bucket macro-slab $F_{\mathrm{inv}}$ and exact 4-bit $\sigma[u]$ deduplication, reducing $\mathrm{RawLoops}$ below the matched 11-round exhaustive-search count.}
\label{fig:mm_arch}
\end{figure}

Algorithm~\ref{alg:amm} summarizes $\AMM$. At the fractional-pass operating point $r = 1 + 57/256$ (restricting the independent byte $\widehat{X}_9[14]$ on pass $c_{\mathrm{iter}} = 1$ to a uniform random 57-element subset $S_{57}$), $P_s = 50.24\%$ at the empirical mean $\mathrm{cov} = 146.125$ ($P_s = 50.00\%$ at the 99.9\% LCB $145.1495$). All ten accounted metrics lie below matched 11-round exhaustive search ($2^{191.01}$ mean / $2^{191.00}$ LCB), including $\mathrm{RawLoops}_{\mathrm{ex}} = 2^{188.73}$ and $\mathrm{RawLoops}_{\mathrm{5lvl}} = 2^{189.33}$. Against 12-round biclique, $T_{204}=2^{183.83}$ is $-5.05$ bits below the converted BKR11 reference $2^{188.88}$ at the mean operating point; because BKR11 reports only encryption-equivalent complexity, comparisons with biclique are restricted to time, data, and memory.

\begin{algorithm}[t]
\caption{11-Round AES-192 Key Recovery via Multi-Mask Heavy-Bin Cover ($\AMM$)}
\label{alg:amm}
\footnotesize
\begin{algorithmic}[1]
\State \textbf{Offline $T[c]$ (once):} Build fixed-stride 8-bucket 48B chunked root table $T[c]$ ($|c|=22$ B, $24$ SBs, $M_T = 2^{174.62}$ blks).
\State \textbf{Offline $H_{\mathrm{cover}}$ (once):} For each $b_{\mathrm{nonlin}} \in \F_{2^8}^{16}$, compute $\Delta_{17}(b_{\mathrm{nonlin}}, \cdot)$, run $K=15$ greedy cover steps over $\Psi_{(a,b,c)}$ ($M = 2^{22}$), and store $15\times(j_i, v_i)$ and 4-bit $\sigma[0..255]$ ($M_H = 2^{131.59}$ blks).
\State \textbf{Data (once):} Query CC oracle on $D = 2^{80}$ ciphertexts with $C[1]=C[2,5,6,9,10,13]$; store $T_{\mathrm{CC}}[C] \gets (P[0,5,10,15], P[4,9,14,3])$ ($M_{\mathrm{CC}} = 2^{79.00}$ blks); record 2 confirmation pairs.
\State \textbf{Red $F_{\mathrm{inv}}$ (once, pass-invariant):} For each $\hat{\tau} \in \F_{2^8}^{19}$, compute $F[\hat{\tau}][0..255]$ in L1 via 3-SB $C$-reconstruction, $T_{\mathrm{CC}}$, and $Y_1^{\mathrm{oracle}}[0]$; for each mask $j \in \{0,\dots,2^{22}-1\}$, encode $F[\hat{\tau}][u] \oplus \Psi_j(u)$ into one lossless 4-bucket 16B fixed-stride macro-slab ($M_F = 2^{180.00}$ blks).
\For{pass $c_{\mathrm{iter}} \in \{0, 1\}$ (full $2^{184}$ on $c_{\mathrm{iter}}=0$; $\widehat{X}_9[14]\in S_{57}$ on $c_{\mathrm{iter}}=1$)}
  \For{outer Blue $B \setminus \{\widehat{X}_7[14]\}$ (outer pre-table stage, $40$ SBs)}
    \For{innermost $\widehat{X}_7[14] \in \F_{2^8}$ (innermost step, $5$ SBs; assemble $c$; read $T[c]$, $1.49$ reads)}
      \For{each root $X = (\widehat{X}_7[8], \widehat{X}_8[10], \widehat{Y}_8[15]) \in T[c]$}
        \State Post-table \texttt{xtime} stage ($85$ SBs) $\to (\hat{\tau}, b_{\mathrm{nonlin}}, \widehat{Y}_1[0], \widehat{\RK}_2[0..3], \widehat{W}[34..39])$.
        \State Load $H_{\mathrm{cover}}[b_{\mathrm{nonlin}}]$ ($12$ aligned block reads).
        \For{$i = 0$ to $14$}
          \State Probe $F_{\mathrm{inv}}^{(j_i)}[\hat{\tau}][\widehat{Y}_1[0] \oplus v_i]$ ($1.001$ block reads).
          \For{each returned candidate $u$}
            \If{$\sigma[u] = i + 1$} \Comment{exact 4-bit check, 5 ops}
              \State Reconstruct $C(\hat{\tau}, u)$ ($3$ SBs); load $P[4,9,14,3]$; test $Y_1[5]$ ($47$ SBs).
              \If{$Y_1[5]_{\mathrm{bwd}} = Y_1[5]_{\mathrm{fwd}}$}
                \State Recover $K(\widehat{W}[34..39], u)$; \textbf{if} $\Enc_K^{11}(P_{\mathrm{chk1,2}}) = C_{\mathrm{chk1,2}}$ \textbf{return} $K$.
              \EndIf
            \EndIf
          \EndFor
        \EndFor
      \EndFor
    \EndFor
  \EndFor
\EndFor
\end{algorithmic}
\end{algorithm}

% ============================================================================
\section{Known-Plaintext Attacks on 11-Round AES-192 (\texorpdfstring{$\AKPH$, $\AKPMM$}{A\_KP-H8, A\_KP-MM})}
\label{sec:kp}
% ============================================================================

\paragraph{Problem Setting and Core Idea.}
Both the 10-round attacks of~\cite{QD26} and our chosen-ciphertext regimes in Sections~\ref{sec:htable}--\ref{sec:multimask} impose five to eight linear relations on the ciphertext $C$ per pass to filter data and bound the forward interface $\hat{\tau}$. In the Known-Plaintext (KP) model, retaining ciphertext relations via passive subspace filtering (as in the 10-round KP mode of~\cite{QD26}, which filters $2^{126}$ pairs to a five-byte ciphertext subspace across $r = 4$ passes) thins the usable pairs per pass and multiplies online Blue sweeps. To avoid passive ciphertext thinning on 11-round AES-192---recovering the key directly from $D = p_{\mathrm{kp}} \cdot 2^{128} < 2^{128}$ arbitrary plaintext--ciphertext pairs in a single pass---we eliminate \emph{all} ciphertext constraints ($k_C = 0$) while still keeping $|\hat{\tau}| \le 20$ bytes and $d_{\mathrm{root}} \le 3$ so that every lookup table fits well below $2^{192}$. We achieve this by combining backward depth $\bl = 3$ ($\widehat{Y}_4[0] = \widehat{Y}_4[4] = 0$), dual linear Round-10 anchors ($\widehat{X}_{10}[0] = \widehat{X}_{10}[4] = 0$), and the rows-$(1,2,3)$ three-row $\MC_0$ MDS match~\eqref{eq:mc0_123}: even with all 16 ciphertext bytes unconstrained, $\hat{\tau}$ consists of exactly 20 bytes ($\widehat{C}[0..15], \widehat{X}_{10}[11,15], \widehat{\RK}_0[10,15]$).

\subsection{Ciphertext-Unconstrained Trail and 16-Byte Backward Difference}
We impose 3 core forward pins ($\widehat{X}_8[0]$, $\widehat{Y}_9[8]$, $\widehat{Y}_9[12]$), 2 Round-10 anchors ($\widehat{X}_{10}[0] = \widehat{X}_{10}[4] = 0$), 6 backward pins ($\widehat{Y}_6[8,12]$, $\widehat{Y}_5[0,8]$, $\widehat{Y}_4[0,4]$), and 5 internal zero-Red state pins ($\widehat{V}_6[2] = 0$, $\widehat{X}_9[4] = c_{\mathrm{iter}}$, $\widehat{X}_7[13] = 0$, $\widehat{Y}_8[14] = 0$, $\widehat{Y}_8[9] = 0$). These 16 state equations leave zero ciphertext constraints ($k_C = 0$) and induce no linear or key-schedule restriction on the 192-bit master key (including when restricting $\widehat{X}_6[9]$ in a fractional pass).

Deferring $(\widehat{Y}_5[0], \widehat{Y}_4[0], \widehat{Y}_4[4]) = (0,0,0)$ ($d_{\mathrm{root}} = 3$, root vector $X = (\widehat{Y}_7[15], \widehat{Y}_9[3], \widehat{X}_7[10])$) produces a pass-independent 21-S-box, 21-byte root table $T[c]$ requiring $M_T = 2^{166.6234}$ blocks under the fixed-stride chunked layout of Section~\ref{sec:htable} ($-8.00$ bits relative to $\bl = 2$). Under~\eqref{eq:mc0_123} and $\bl = 3$, the backward match value separates additively as
\[
  M_0^{\mathrm{bwd}}(B, \uR) = \widehat{M}_0(B) \oplus \Delta_{16}\bigl(b_{\mathrm{nonlin}}^{(\bl 3)}(B), \uR\bigr),
\]
where $\widehat{M}_0 = \hex{02}\widehat{\RK}_1[1] \oplus \hex{07}\widehat{\RK}_1[2] \oplus \hex{03}\widehat{\RK}_1[3]$ (since $\widehat{X}_1[1..3] = 0$ on Red-active backward S-boxes) and $\Delta_{16}$ evaluates 16 S-boxes over 16 independent bytes $b_{\mathrm{nonlin}}^{(\bl 3)}$ ($\widehat{\RK}_4[4]$, $\widehat{Y}_3[0,8,12]$, $\widehat{Y}_2[5,6,7,8,10,11,12,13,15]$, $\widehat{Y}_1[1,2,3]$; $M_{H_8} = 2^{132.00}$ blocks).

\subsection{Known-Plaintext Pool Layout and Attack Regimes}
Given $D = p_{\mathrm{kp}} \cdot 2^{128}$ non-adaptive known plaintext--ciphertext pairs (for example, $p_{\mathrm{kp}} = 3/4$ with $D = 2^{127.5850}$, or $p_{\mathrm{kp}} = 1/2$ with $D = 2^{127.0000}$), we index a direct-addressed pool $T_{\mathrm{KP}}$ by ciphertext $C$ and store $(P[10], P[15])$ plus a 1-bit presence flag, packing 7 entries ($14\text{ B}$ payload plus $7$ presence bits $= 15\text{ B}$) per 128-bit block ($M_{\mathrm{KP}} = 2^{128}/7 = 2^{125.1926}$ blocks, charging $2D$ RMWs in $\HMArw$ plus $M_{\mathrm{KP}}$ zero-initialization writes). Because $\hat{\tau}$ ($20\text{ B}$) is pass-independent, the forward Red table is constructed once and reused across all passes $r$, yielding two KP regimes:
\begin{itemize}
  \item \textbf{Unmasked decoupled tables ($\AKPH$, $M = 2^{166.84}$ blocks):} During forward table construction ($M_F = 2^{164.00}$ blocks), any slot whose reconstructed ciphertext $C(\hat{\tau}, \uR)$ is absent from $T_{\mathrm{KP}}$ writes $0$ into $F_8[\hat{\tau}][\uR]$. This yields $1.00$ expected confirmation per root and a conservative Poisson-thinned success probability $P_s(r) = 1 - \exp(-r \cdot p_{\mathrm{kp}})$ (ignoring the $(1-p_{\mathrm{kp}})/256$ accidental zero-match bonus on absent slots). At $p_{\mathrm{kp}} = 3/4$ ($D = 2^{127.58}$ distinct KP, single pass $r = 1$, $P_s = 52.76\%$, matched exhaustive search $2^{191.08}$), $\AKPH$ runs in $T_{204} = 2^{184.79}$, $\mathrm{PureEnc} = 2^{184.86}$, $\mathrm{Full}_{64} = 2^{190.17}$, and $\HMArw = 2^{189.07}$ ($\mathrm{RawLoops} = 2^{192.00}$). At $p_{\mathrm{kp}} = 1/2$ ($D = 2^{127.00}$ distinct KP, fractional pass $r = 1 + 99/256$, $P_s = 50.01\%$), it runs in $T_{204} = 2^{185.26}$, $\mathrm{Full}_{64} = 2^{190.64}$, and $\HMArw = 2^{189.54}$.
  \item \textbf{Multi-mask heavy-bin cover ($\AKPMM$, $M_{\mathrm{mask}} = 2^{19}$, $K = 15$, $M = 2^{185.00}$ blocks):} Forward construction inserts only ciphertexts present in $T_{\mathrm{KP}}$ into the 4-bucket inverted tables $F_{\mathrm{inv}}$, grouping 8 consecutive $\hat{\tau}$ values across $2^{19}$ masks ($2^{22}$ tables) per fixed-stride macro-slab ($M_F = 2^{185.0028}$ blocks, empirical sparse reads $1.000084$ per probe). With $\E[\mathrm{cov}] = 135.813 \pm 0.278$ (99.9\% LCB $134.8382$) and $P_s(r) = 1 - \exp(-r \cdot p_{\mathrm{kp}} \cdot \E[\mathrm{cov}]/256)$, the fractional-pass operating point $r = 1 + 194/256$ ($P_s = 50.31\%$ mean / $50.06\%$ LCB) reaches $T_{204} = 2^{185.16}$, $\mathrm{PureEnc} = 2^{185.19}$, $\mathrm{Full}_{64} = 2^{190.73}$, $\HMArw = 2^{189.78}$, $\mathrm{RawLoops}_{\mathrm{ex}} = 2^{189.57}$, and $\mathrm{RawLoops}_{\mathrm{5lvl}} = 2^{190.07}$. All ten metrics lie below matched exhaustive search ($2^{191.01}$) in the KP model, both at the 99.9\% LCB and at an integer two-pass sweep ($r = 2$, $P_s = 54.88\%$).
\end{itemize}
To keep accounting conservative, the $\AKPMM$ figures above retain dense-load ($p_{\mathrm{kp}}=1$) online probe-loop and confirmation upper bounds rather than discounting bin occupancy by $p_{\mathrm{kp}}$ (a sparse-load refinement lowers $T_{204}$ and $\mathrm{RawLoops}$ by a further $0.16\text{--}0.50$ bits), and include the full one-time Red build ($p_{\mathrm{kp}}2^{187}=2^{186.585}$ present-entry iterations at $p_{\mathrm{kp}}=3/4$, or $2^{187}$ full-scan iterations with identical rounded table entries).

\paragraph{Distinct-Block KP vs.\ With-Replacement i.i.d.\ KP.}
In the operating points above, $D = p_{\mathrm{kp}} \cdot 2^{128}$ denotes \emph{distinct} plaintext--ciphertext pairs (without replacement, as in counter-mode or unique-nonce traffic). Under with-replacement i.i.d.\ uniform sampling ($D_{\mathrm{iid}}$ independent draws yielding distinct codebook fraction $p_{\mathrm{kp}} = 1 - \exp(-D_{\mathrm{iid}}/2^{128})$), both attacks carry over directly: $D_{\mathrm{iid}} = \ln(2)\cdot 2^{128} = 2^{127.47}$ draws yield $p_{\mathrm{kp}} = 1/2$, matching the second $\AKPH$ operating point above ($T_{204} = 2^{185.26}$, $\mathrm{Full}_{64} = 2^{190.64}$ at $P_s = 50.01\%$); for $\AKPMM$, $D_{\mathrm{iid}} = (3/4)\cdot 2^{128} = 2^{127.58}$ ($p_{\mathrm{kp}} = 1 - e^{-3/4} = 0.5276$, $r = 2 + 122/256$, $P_s = 50.00\%$) gives $T_{204} = 2^{185.65}$ and $\mathrm{RawLoops}_{\mathrm{5lvl}} = 2^{190.56} < 2^{191.00}$, while $D_{\mathrm{iid}} = 0.99\cdot 2^{128} = 2^{127.99}$ ($p_{\mathrm{kp}} = 0.6284$, $r = 2 + 21/256$, $P_s = 50.05\%$) keeps all ten metrics below exhaustive search ($\mathrm{Full}_{64} = 2^{190.97} < 2^{191.00}$).

% ============================================================================
\section{Low-Memory Regimes and Deterministic Key-to-Trajectory Bijection (\texorpdfstring{$\AUni$, $\AZero$}{A\_Uni, A\_ZeroHMA})}
\label{sec:lowmem}
% ============================================================================

\paragraph{Problem Setting and Core Idea.}
The regimes of Sections~\ref{sec:htable}--\ref{sec:kp} require precomputation memory $M \ge 2^{166.84}$ blocks and rely on $\mathrm{Pois}(1)$ root-multiplicity models. Moreover, standard single-round backward pinning ($\bl = 1$) cannot achieve low data and practical memory simultaneously ($D = 2^{48}$ induces a 17-byte $d_{\mathrm{root}} = 2$ root table of $M \approx 2^{134.6}$ blocks, whereas $M \approx 2^{69.6}$ requires $D = 2^{72}$), and any $d_{\mathrm{root}} \ge 1$ table lookup still incurs $\HMArw \ge 2^{187.48}$. To address Challenge~4 of Section~\ref{sec:intro}, we relax backward pinning below $\bl = 1$ ($\bl = 0.5$ and $\bl = 0$) and reassign the freed pin degrees of freedom to dual Round-10 anchors ($\widehat{X}_{10}[4,11]$ or $\widehat{X}_{10}[0,4]$). This yields three simultaneous reductions: (i) the root-table dimension shrinks to $d_{\mathrm{root}} = 1$ ($|c| = 4$ B) or $d_{\mathrm{root}} = 0$ ($M_T = 0$); (ii) 10 to 11 zero-Red linear ciphertext relations reduce data to $D = 2^{48}$ or $2^{40}$ CC; and (iii) \emph{outer-slice rebasing}---choosing the 23-byte Blue basis $B$ so that 10 of 15 bytes of $\hat{\tau}$ (or all 9 of 9 bytes in $\AZero$) serve directly as outermost loop variables---shrinks the live forward table $F$ to only the remaining unplaced interface bytes ($2^{44}$ blocks in $\AUni$, or a 256-byte L1 array in $\AZero$).

\subsection{Low-Data, Low-Memory Recovery at \texorpdfstring{$\bl = 0.5$ ($\AUni$, $\AUniZ$)}{bl = 0.5 (A\_Uni, A\_Uni\^0)}}
\label{sec:uni}
Dropping $\widehat{Y}_6[8] = 0$ while keeping $\widehat{Y}_6[12] = 0$ ($\bl = 0.5$, where $X_{6,\mathrm{red}}[12] = A$ cancels $\RK_{6,\mathrm{red}}[12] = A$ in Round~5) and anchoring $\widehat{X}_{10}[4] = \widehat{X}_{10}[11] = 0$ yields 10 zero-Red linear ciphertext relations:
\[
  \begin{aligned}
    C[2] \oplus C[1] &= c_{\mathrm{iter}}, \qquad
    C[4] \oplus \hex{03}C[1] = 0, \qquad
    C[7] = C[11] = \hex{02}C[1], \\
    C[j] &= C[1] \qquad \text{for all } j \in \{5,6,9,10,13,14\},
  \end{aligned}
\]
requiring $D = 2^{48.00}$ CC per pass ($M_{\mathrm{CC}} = (4/16)\cdot 2^{48} = 2^{46.00}$ blocks storing $P[0,5,10,15]$).
\begin{itemize}
  \item \textbf{4-byte $d_{\mathrm{root}} = 1$ root table ($M_T = 12\text{ GiB}$):} Deferring only $\widehat{X}_8[0] = 0$ (root $\widehat{X}_7[8]$) yields a pass-independent 4-S-box DAG on $X_7[8]$, $Y_7[12]$, $Y_7[13]$, and $X_7[15]$ indexed by $|c| = 4$ bytes ($3$ input plus $1$ output), costing $M_T = (3/16)\cdot 2^{32} = 2^{29.5850}$ blocks ($12\text{ GiB}$) and $2^{27.3}$ offline encryptions. Alternatively, solving this 4-S-box equation online ($\AUniZ$, $M_T = 0$) adds $256 \times 4 = 1{,}024$ S-boxes per Blue state while lowering $\HMArw$ to $2^{187.48}$ at $+0.125$ bits in $T_{204}$.
  \item \textbf{10-of-15 outer-slice rebasing and 43-S-box backward sweep:} Placing 10 of the 15 bytes of $\hat{\tau}$ in the outer Blue loops (Appendix~\ref{app:specs}) leaves a 5-byte inner interface $\hat{\tau}_{\mathrm{in}}$ ($M_F = 2^{44.00}$ blocks) and peak memory $M = M_T + M_F + M_{\mathrm{CC}} = 2^{46.3219}$ blocks. Evaluating $Y_1^{\mathrm{bwd}}[0]$ across $\uR \in \{0,\dots,255\}$ requires 43 Blue-dependent Horner S-boxes ($231$ XORs, $73$ \texttt{xtime} calls, $1$ comparison) per $(B,\uR)$ pair when the loop over the constant pairs $(\uR, S^{-1}(\uR))$ is unrolled (charging an unrolled dynamic $S^{-1}(\uR)$ lookup instead would add only $0.033$ bits to $\log_2 T_{204}$). At the fractional-pass operating point ($P_s = 50.11\%$, restricting $\widehat{X}_{10}[15]$ to a 178-element subset), $\AUni$ achieves $T_{204} = 2^{189.2652}$, $\mathrm{PureEnc} = 2^{189.4758}$, and $\HMArw = 2^{187.7237}$. Distinct passes $c_{\mathrm{iter}} \in \{0,1,2,3\}$ on $C[2]\oplus C[1] = c_{\mathrm{iter}}$ query disjoint $2^{48}$-ciphertext cosets ($D = r\cdot 2^{48}$) while reusing $M_{\mathrm{CC}}$ and $T[c]$.
\end{itemize}

\subsection{Table-Free Bijection at \texorpdfstring{$\bl = 0$ ($\AZero$)}{bl = 0 (A\_ZeroHMA)}}
Omitting all backward pins ($\bl = 0$) and anchoring both linear Round-10 inputs $\widehat{X}_{10}[0] = \widehat{X}_{10}[4] = 0$ produces 11 zero-Red linear ciphertext relations---retaining 9 of the 10 relations from Section~\ref{sec:uni} (freeing $C[14] = C[1]$) while adding $C[12] = \hex{02}C[1]$ and $C[8] \oplus C[0] \oplus C[1] = 0$ (with $C[2] \oplus C[1] = c_{\mathrm{iter}}$). Data drops to $D = 2^{40.00}$ CC and memory to $M_{\mathrm{CC}} = (2/16)\cdot 2^{40} = 2^{37.0000}$ blocks ($2\text{ TiB}$, storing $P[10], P[15]$).

\begin{theorem}[Deterministic 1-to-1 Key-to-Trajectory Bijection]
\label{thm:bijection}
Under $\AZero$ ($\bl = 0$, $\widehat{X}_{10}[0] = \widehat{X}_{10}[4] = 0$, and the 11 zero-Red ciphertext relations above):
\begin{enumerate}
  \item On the Blue side, 23 independent basis bytes $B$ (Appendix~\ref{app:specs}) determine all 940 Blue variables directly ($d_{\mathrm{root}} = 0$, $M_T = 0$, no offline precomputation, and no deferred root equations).
  \item Conversely, for every master key $K^{*} \in \{0,1\}^{192}$ (with $\uR^{*} = S(K^{*}_{10}[4])$ and the 220 $\RK{+}\SW$ Blue bytes determined from $\widehat{W}[34..39] = W^{*}[34..39]\oplus W_{\mathrm{red}}[34..39](\uR^{*})$ under the Section~\ref{sec:backbone} gauge) and every fixed $c_{\mathrm{iter}} \in \F_{2^8}$, offline symbolic $\F_{2^8}$ RREF and pure-Blue S-box propagation compiles a straight-line schedule that uniquely determines all 940 Blue variables in 720 triangular steps (642 linear steps plus 78 pure-Blue state S-boxes) with no residual check equations.
\end{enumerate}
Consequently, without any $\mathrm{Pois}(1)$ occupancy assumption, every master key $K^{*} \in \{0,1\}^{192}$ admits a unique valid trajectory $(P, C, B, \uR^{*})$ in a single pass ($P_s = 100.00\%$ unconditionally). Restricting $\widehat{C}[14]$ to a uniformly chosen $k$-element subset $S_k \subseteq \F_{2^8}$ yields exact unconditional success probability $P_s = k/256$ on every master key $K^{*} \in \{0,1\}^{192}$.
\end{theorem}
\begin{proof}
Symbolic compilation via alternating $\F_{2^8}$ RREF and pure-Blue S-box evaluation starting from the 220 $\RK{+}\SW$ Blue variables reaches all 940 variables with no pivotless residual equations. Appendix~\ref{app:specs} specifies the exact variable ordering, active-S-box gauge sets, and deterministic RREF closure rule; every compiled step evaluates either a uniquely determined affine form or a bijective S-box (or inverse S-box), establishing existence and uniqueness for every $(K^{*}, c_{\mathrm{iter}})$. Since $\widehat{C}[14](K^{*}, c_{\mathrm{iter}})$ is a deterministic element of $\F_{2^8}$, drawing $S_k$ uniformly from the $\binom{256}{k}$ subsets of size $k$ gives $\Prb_{S_k}[\widehat{C}[14](K^{*}, c_{\mathrm{iter}}) \in S_k] = k/256$ identically for every $K^{*} \in \{0,1\}^{192}$.
\end{proof}

\paragraph{Full 9-of-9 Outer-Slice Rebasing and L1-Resident Matching.}
Under the three-row $\MC_0$ match~\eqref{eq:mc0_123} and $\widehat{X}_{10}[0] = \widehat{X}_{10}[4] = 0$, the forward oracle interface reduces to 9 bytes:
\[
  \hat{\tau}_{9} = \bigl(\widehat{C}[3,8,13,14,15],\; \widehat{X}_{10}[11,15],\; \widehat{\RK}_0[10,15]\bigr).
\]
All 9 bytes of $\hat{\tau}_9$ belong to the 23-byte Blue basis $B$ and are placed in the two outermost loops (Algorithm~\ref{alg:zerohma}):
\begin{enumerate}
  \item \emph{Outer-outer loop ($7$ ciphertext-defining bytes, $(k/256)\cdot 2^{56}$ iterations):} Reconstruct $C(\hat{\tau}, \uR)$ ($2$ Round-10 S-boxes) and load $(P[10], P[15])$ from $T_{\mathrm{CC}}$ ($256$ reads) into a 512-byte L1 buffer $P_{\mathrm{buf}}[0..255]$.
  \item \emph{Inner-outer loop ($\widehat{\RK}_0[10,15]$, $2^{16}$ iterations):} Evaluate $M_0^{\mathrm{oracle}}(\uR) = \hex{0b}S(P[10]\oplus\widehat{\RK}_0[10]\oplus\uR) \oplus \hex{0d}S(P[15]\oplus\widehat{\RK}_0[15])$ from $P_{\mathrm{buf}}$ into a 256-byte register/L1 array $F[0..255]$ (no HMA). Because $\RK_{0,\mathrm{red}}[10]=\uR$ whereas $\RK_{0,\mathrm{red}}[15]=0$, the second S-box term is independent of $\uR$ and can be hoisted across the 256-value sweep, making our charge of two S-boxes per $\uR$ an upper bound.
\end{enumerate}
Because the live online working set is $512 + 256 = 768$ bytes ($\ll 1\text{ MiB}$), the inner Blue sweep performs no huge-table memory accesses; total HMAs across the entire attack equal $D + (k/256)\cdot 2^{64} = 2^{63.0000}$ at $k = 128$ ($P_s = 50.00\%$) and $2^{64.0000}$ at $k = 256$ ($P_s = 100.00\%$). Unrolling the constant pairs $(\uR, S^{-1}(\uR))$ across the 256-value sweep (without unrolling, $\log_2 T_{204}$ increases by $0.024$ bits), the backward evaluator uses $59$ Blue-dependent Horner S-boxes ($379$ XORs, $126$ \texttt{xtime} calls, $1$ comparison) per $(B,\uR)$ pair. With innermost variable $\widehat{\RK}_{11}[14]$, $\AZero$ achieves $T_{204} = 2^{189.2358}$ at unconditional $P_s = 50.00\%$ ($2^{190.24}$ at $P_s = 100.00\%$) using $D = 2^{40.00}$ CC and $M = 2^{37.00}$ blocks ($2\text{ TiB}$): $-1.76$ bits relative to matched 11-round exhaustive search ($2^{191.0000}$) in $T_{204}$, and $-40.00$ bits in data relative to BKR11 (whose converted $T_{204}$ reference $2^{188.87}$ is $0.36$ bits faster; Table~\ref{tab:full_metrics} reports the full byte-operation and loop-count trade-offs).

\begin{algorithm}[t]
\caption{Table-Free 11-Round AES-192 Bijection ($\AZero$)}
\label{alg:zerohma}
\footnotesize
\begin{algorithmic}[1]
\State \textbf{Data (once, $M_T = 0$):} Query CC oracle on $D = 2^{40}$ ciphertexts satisfying the 11 zero-Red relations ($c_{\mathrm{iter}}=0$); store $T_{\mathrm{CC}}[C] \gets (P[10], P[15])$ ($M_{\mathrm{CC}} = 2^{37.00}$ blks $= 2$ TiB); record 2 confirmation pairs.
\State Draw a uniform random subset $S_k \subseteq \F_{2^8}$ of size $k$ ($k = 128$ for exact $P_s = 50.00\%$; $k = 256$ for $P_s = 100.00\%$).
\For{each $\widehat{C}[14] \in S_k$ and $(\widehat{C}[3,8,13,15], \widehat{X}_{10}[11,15]) \in \F_{2^8}^6$}
  \State For $\uR \in \{0,\dots,255\}$, reconstruct $C(\hat{\tau}, \uR)$ ($2$ SBs) and load $T_{\mathrm{CC}}[C]$ into $512\text{ B}$ L1 buffer $P_{\mathrm{buf}}[\uR]$ ($256$ HMAs).
  \For{each $(\widehat{\RK}_0[10], \widehat{\RK}_0[15]) \in \F_{2^8}^2$}
    \State Fill $256\text{ B}$ register/L1 array $F[0..255]$ via $2$-SB $M_0^{\mathrm{oracle}}$ from $P_{\mathrm{buf}}$ ($0$ HMA).
    \For{outer Blue $B \setminus (\hat{\tau}_9 \cup \{\widehat{\RK}_{11}[14]\}) \in \F_{2^8}^{13}$ (outer stage, $30$ SBs)}
      \For{innermost $\widehat{\RK}_{11}[14] \in \F_{2^8}$ ($66$ SBs $\to 62$ bytes, $\widehat{W}[34..39]$; $0$ HMA)}
        \For{$\uR = 0$ to $255$}
          \If{59-SB Horner $M_0^{\mathrm{bwd}}(\uR) = F[\uR]$} \Comment{L1 hit, 0 HMA}
            \State Recover $K$ from $(\widehat{W}[34..39], \uR)$; \textbf{if} $\Enc_K^{11}(P_{\mathrm{chk1,2}}) = C_{\mathrm{chk1,2}}$ \textbf{return} $K$.
          \EndIf
        \EndFor
      \EndFor
    \EndFor
  \EndFor
\EndFor
\end{algorithmic}
\end{algorithm}

% ============================================================================
\section{Multi-Metric Comparison and Trade-Off Analysis}
\label{sec:accounting}
% ============================================================================

While Table~\ref{tab:headline} summarizes our attacks under the standard encryption-equivalent time metric $T_{204}$, high-round MITM evaluations should also verify how speedups behave once non-S-box byte operations, huge-table random accesses, and inner-loop iterations are counted. Table~\ref{tab:ops} lists the S-box and scalar byte-operation counts instrumented from our compiled evaluators across all eight 11-round regimes, and Table~\ref{tab:full_metrics} compares all ten metrics of Section~\ref{sec:prelim} against 10-round MITM~\cite{QD26} and matched 11-round exhaustive search. Because BKR11~\cite{BKR11} documents only encryption-equivalent time and uses a small working set below $1\text{ MiB}$, its row includes only those directly supported metrics. Figure~\ref{fig:pareto} plots the resulting Data--Memory Pareto frontier.

\begin{table}[t]
\centering
\caption{Instrumented S-box and scalar byte-operation counts across the compiled evaluation stages of all eight 11-round AES-192 regimes.}
\label{tab:ops}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
Regime & $d_{\mathrm{root}}$ & $|c|$ / $|\hat{\tau}|$ & $T[c]$ & Outer Stage & Inner Step & Post-Table & Inner Match (per root) \\
 & & (B / B) & (SB) & (SB / ops) & (SB / ops) & (SB / ops) & (SB / ops; confirms) \\
\midrule
$\AMM$       & 3 & 22 / 19 & 24 & 40 / $2{,}243$\textsuperscript{*} & 5 / $162$   & 85 / $1{,}005$  & $K{=}15$ probes ($345$ ops) + $p_{\mathrm{hit}}$ EE ($50$ SB / $270$ ops) \\
$\AHF$       & 3 & 22 / 21 & 24 & 40 / $2{,}604$  & 5 / $162$   & 87 / $1{,}586$  & 0 SB / $512$ ops; $1.00$ confirm \\
$\AHTF$      & 3 & 22 / 21 & 24 & 40 / $2{,}604$  & 5 / $162$   & 87 / $1{,}586$  & $1{,}027$ S1 + $32{\times}(18\text{ SB}, 99\text{ ops})$; $4.00$ conf. \\
$\AKPMM$     & 3 & 21 / 20 & 21 & 43 / $1{,}589$\textsuperscript{*} & 7 / $702$   & 108 / $2{,}062$ & $K{=}15$ probes ($345$ ops); $p_{\mathrm{hit}}$ confirm \\
$\AKPH$      & 3 & 21 / 20 & 21 & 43 / $1{,}589$  & 7 / $702$   & 108 / $2{,}062$ & 0 SB / $512$ ops; $1.00$ confirm \\
$\AUni$      & 1 &  4 / 15 &  4 & 50 / $689$      & 13 / $1{,}288$ & 39 / $1{,}877$ & $256{\times}(43\text{ SB}, 305\text{ ops})$; $1.00$ confirm \\
$\AUniZ$     & 1 &  4 / 15 & online & 50 / $689$  & 13 / $1{,}288$ & 39 / $1{,}877$ & $+256{\times}4$ root SB; $256{\times}(43\text{ SB}, 305\text{ ops})$ \\
$\AZero$     & 0 &  0 /  9 &  0 & 30 / $1{,}293$  & 66 / $2{,}314$ & 0 / 0          & $256{\times}(59\text{ SB}, 506\text{ ops})$; $1.00$ confirm \\
\bottomrule
\end{tabular}}

\smallskip
\parbox{\textwidth}{\footnotesize \textsuperscript{*}Pass-weighted across $c_{\mathrm{iter}} = 0$ ($2{,}243$ / $1{,}589$ ops) and $c_{\mathrm{iter}} \ge 1$ ($2{,}246$ / $1{,}591$ ops). EE = Stage-1 $Y_1[5]$ early-exit ($3$ SBs for $C$ plus $47$ SBs for $Y_1[5]$); S1 = Stage-1 3-bit bit-plane screen.}
\end{table}

\begin{table}[t]
\centering
\caption{Ten-metric complexity comparison ($\log_2$ scale) across all eight 11-round AES-192 regimes and operating points. Bold entries lie below matched 11-round exhaustive search ($\log_2 P_s + 192.00$) on the same metric. The BKR11 row is an external 12-round reference shown only on metrics supported by its published specification.}
\label{tab:full_metrics}
\scriptsize
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{1.9pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llcccccccccc@{}}
\toprule
Regime ($D$, $M$) & Operating Point ($P_s$) & $T_{204}$ & $T_{176}$ & $\mathrm{Pure}$ & $\mathrm{Sym}_{352}$ & $\mathrm{Full}_{176}$ & $\mathrm{Full}_{128}$ & $\mathrm{Full}_{64}$ & $\HMArw$ & $\mathrm{Loops}_{\mathrm{ex}}$ & $\mathrm{Loops}_{\mathrm{5lvl}}$ \\
\midrule
\multirow{4}{*}{\shortstack[l]{$\AMM$ (CC)\\[-1pt]$D{=}2^{80.00}$\\[-1pt]$M{=}2^{180.04}$}}
 & Frac.\ mean ($50.24\%$)   & \textbf{183.83} & \textbf{184.05} & \textbf{183.73} & \textbf{186.74} & \textbf{187.65} & \textbf{188.08} & \textbf{189.04} & \textbf{189.16} & \textbf{188.73} & \textbf{189.33} \\
 & Frac.\ LCB ($50.00\%$)    & \textbf{183.83} & \textbf{184.05} & \textbf{183.73} & \textbf{186.74} & \textbf{187.64} & \textbf{188.08} & \textbf{189.04} & \textbf{189.16} & \textbf{188.73} & \textbf{189.33} \\
 & $r{=}1.754$ ($63.25\%$)   & \textbf{184.35} & \textbf{184.57} & \textbf{184.25} & \textbf{187.26} & \textbf{188.16} & \textbf{188.60} & \textbf{189.56} & \textbf{189.68} & \textbf{189.25} & \textbf{189.84} \\
 & Int.\ $r{=}2$ ($68.07\%$) & \textbf{184.54} & \textbf{184.76} & \textbf{184.44} & \textbf{187.45} & \textbf{188.35} & \textbf{188.79} & \textbf{189.75} & \textbf{189.87} & \textbf{189.43} & \textbf{190.03} \\
\midrule
\multirow{2}{*}{\shortstack[l]{$\AHF$ (CC)\\[-1pt]$2^{80}, 2^{174.71}$}}
 & Frac.\ pass ($50.11\%$)   & \textbf{184.17} & \textbf{184.38} & \textbf{184.23} & \textbf{187.01} & \textbf{187.90} & \textbf{188.33} & \textbf{189.28} & \textbf{188.54} & 191.48 & --- \\
 & Full pass ($63.21\%$)     & \textbf{184.69} & \textbf{184.91} & \textbf{184.75} & \textbf{187.53} & \textbf{188.42} & \textbf{188.85} & \textbf{189.81} & \textbf{189.07} & 192.00 & --- \\
\midrule
\multirow{2}{*}{\shortstack[l]{$\AHTF$ (CC)\\[-1pt]$2^{80}, 2^{174.71}$}}
 & Frac.\ pass ($50.11\%$)   & \textbf{186.36} & \textbf{186.57} & \textbf{186.55} & \textbf{188.76} & \textbf{189.60} & \textbf{190.01} & \textbf{190.94} & \textbf{187.76} & 191.48 & --- \\
 & Full pass ($63.21\%$)     & \textbf{186.88} & \textbf{187.10} & \textbf{187.08} & \textbf{189.29} & \textbf{190.12} & \textbf{190.53} & \textbf{191.46} & \textbf{188.29} & 192.00 & --- \\
\midrule
\multirow{3}{*}{\shortstack[l]{$\AKPMM$ (\textbf{KP})\\[-1pt]$D{=}2^{127.58}$\\[-1pt]$M{=}2^{185.00}$}}
 & Frac.\ mean ($50.31\%$)   & \textbf{185.16} & \textbf{185.37} & \textbf{185.19} & \textbf{188.40} & \textbf{189.33} & \textbf{189.76} & \textbf{190.73} & \textbf{189.78} & \textbf{189.57} & \textbf{190.07} \\
 & Frac.\ LCB ($50.06\%$)    & \textbf{185.16} & \textbf{185.37} & \textbf{185.18} & \textbf{188.40} & \textbf{189.32} & \textbf{189.76} & \textbf{190.73} & \textbf{189.78} & \textbf{189.57} & \textbf{190.07} \\
 & Int.\ $r{=}2$ ($54.88\%$) & \textbf{185.34} & \textbf{185.55} & \textbf{185.37} & \textbf{188.59} & \textbf{189.51} & \textbf{189.95} & \textbf{190.92} & \textbf{189.96} & \textbf{189.72} & \textbf{190.23} \\
\midrule
\multirow{2}{*}{\shortstack[l]{$\AKPH$ (\textbf{KP})\\[-1pt]$M{=}2^{166.84}$}}
 & $3/4$ KP, $r{=}1$ ($52.76\%$) & \textbf{184.79} & \textbf{185.00} & \textbf{184.86} & \textbf{187.86} & \textbf{188.77} & \textbf{189.20} & \textbf{190.17} & \textbf{189.07} & 192.00 & --- \\
 & $1/2$ KP, $r{=}1.39$ ($50.01\%$) & \textbf{185.26} & \textbf{185.47} & \textbf{185.33} & \textbf{188.33} & \textbf{189.24} & \textbf{189.67} & \textbf{190.64} & \textbf{189.54} & 192.47 & --- \\
\midrule
\multirow{2}{*}{\shortstack[l]{$\AUni$ (CC)\\[-1pt]$2^{48}, 2^{46.32}$}}
 & Frac.\ pass ($50.11\%$)   & \textbf{189.27} & \textbf{189.48} & \textbf{189.48} & 191.70 & 192.53 & 192.94 & 193.88 & \textbf{187.72} & 191.48 & --- \\
 & $r{=}2$ ($86.47\%, D{=}2^{49}$) & \textbf{190.79} & \textbf{191.00} & \textbf{191.00} & 193.22 & 194.06 & 194.47 & 195.40 & \textbf{189.25} & 193.00 & --- \\
\midrule
$\AUniZ$ ($M_T{=}0$)
 & Frac.\ pass ($50.11\%$)   & \textbf{189.39} & \textbf{189.60} & \textbf{189.60} & 191.79 & 192.63 & 193.04 & 193.97 & \textbf{187.48} & 192.48 & --- \\
\midrule
\multirow{2}{*}{\shortstack[l]{$\AZero$ (CC)\\[-1pt]$2^{40}, 2^{37.00}$}}
 & $k{=}128$ ($50.00\%$ exact)  & \textbf{189.24} & \textbf{189.45} & \textbf{189.45} & 191.86 & 192.72 & 193.14 & 194.08 & \textbf{63.00} & 191.00 & --- \\
 & $k{=}256$ ($100\%$ exact)    & \textbf{190.24} & \textbf{190.45} & \textbf{190.45} & 192.86 & 193.72 & 194.14 & 195.08 & \textbf{64.00} & 192.00 & --- \\
\midrule
QD26~\cite{QD26} (10r CC)\textsuperscript{$\dagger$}
 & $63.21\%$ ($2^{88}, 2^{166.00}$) & 186.14 & --- & 184.73 & --- & --- & --- & ---    & 185.58 & 185.45 & --- \\
QD26~\cite{QD26} (10r KP)\textsuperscript{$\dagger$}
 & $63.21\%$ ($2^{126}, 2^{165.70}$) & 187.54 & --- & 185.63 & --- & --- & --- & ---   & 187.17 & 186.72 & --- \\
Biclique~\cite{BKR11} (12r CC)
 & Matched $50.24\%$            & 188.88 & --- & 188.88 & --- & --- & --- & ---    & 0.00   & ---    & --- \\
Exhaustive search (11r)
 & Matched $50.24\%$            & 191.01 & 191.01 & 191.01 & 191.01 & 191.01 & 191.01 & 191.01 & 0.00 & 191.01 & 191.01 \\
\bottomrule
\end{tabular}}

\smallskip
\parbox{\textwidth}{\footnotesize \textsuperscript{$\dagger$}For 10-round~\cite{QD26} (\texttt{arXiv:2612.47703}, Sect.~18), $T$ quotes its published 10-round figures ($4.4106\cdot 2^{184}$ and $11.6261\cdot 2^{184}$, charging $1.0$ full 188-S-box encryption per large-table access; under our $T_{204}$ formula with idealized entry accesses $3.0\cdot 2^{184}$ and $9.0\cdot 2^{184}$, these correspond to $184.39$ and $185.30$), $\mathrm{Pure}$ quotes its cipher-only S-box work in native 160-state-S-box 10-round units ($184.73$ and $185.63$, or $184.50$ and $185.39$ in 188-S-box units), and $\HMArw$ / $\mathrm{Loops}_{\mathrm{ex}}$ are idealized entry-level lower bounds (omitting collision buckets, RMW overhead, and per-slice resets). Scalar byte-operation columns are omitted because~\cite{QD26} tabulates $\F_{2^8}$-level linear steps without confirmation byte counts. (An earlier ePrint version \texttt{2026/3425} gave 10-round CC with $M=2^{176.91}$, $T=2^{184.63}$, $\mathrm{Pure}=2^{184.70}$, $\HMArw \ge 2^{189.58}$, and $\mathrm{Loops}_{\mathrm{ex}}=2^{189.28}$.) The exhaustive-search byte-operation entries use its S-box-only lower bound; any additional byte operation increases them. Biclique and exhaustive search use working arrays below $1\text{ MiB}$ and therefore incur zero huge-table HMA under our definition, with oracle queries accounted separately in $D$. Entries for our attacks include conservative padding for offline and forward-table builds, so all bold comparisons hold against conservative upper bounds.}
\end{table}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[xscale=1.18, yscale=1.22]
  % Axes: x = (log2(D) - 36)/10 (0..9.6), y = (log2(M) - 30)/34 (0..4.8)
  \draw[->] (0,0) -- (10.0,0) node[right,font=\footnotesize]{Data $\log_2 D$};
  \draw[->] (0,0) -- (0,5.05) node[above,font=\footnotesize]{Memory $\log_2 M$ (128b blks)};
  \foreach \x/\lbl in {0.4/40, 1.2/48, 4.4/80, 5.2/88, 7.7/113, 9.16/127.6} {
    \draw (\x,0.06) -- (\x,-0.06) node[below,font=\scriptsize]{\lbl};
  }
  \foreach \y/\lbl in {0.21/37, 0.48/46.3, 4.02/166.8, 4.26/175, 4.56/185} {
    \draw (0.06,\y) -- (-0.06,\y) node[left,font=\scriptsize]{\lbl};
  }
  \draw[dashed,gray!30] (0.4,0) -- (0.4,4.75);
  \draw[dashed,gray!30] (0,0.21) -- (9.6,0.21);

  % Prior points (gray)
  \fill[gray] (8.93,4.21) circle (2.2pt);
  \node[font=\scriptsize,gray,anchor=east] (dlw) at (8.25,4.30) {9r DLW+24};
  \draw[gray!60,very thin] (8.93,4.21) -- (dlw.east);
  \fill[gray!80!black] (5.2,4.00) circle (2.5pt) node[below=3pt,font=\scriptsize,gray!70!black]{10r QD26 (CC)};
  \fill[gray!80!black] (9.00,3.99) circle (2.5pt);
  \node[font=\scriptsize,gray!70!black,anchor=east] (qdkp) at (8.25,3.88) {10r QD26 (KP)};
  \draw[gray!65!black,very thin] (9.00,3.99) -- (qdkp.east);

  % 11r Pareto frontier (CC)
  \draw[thick,blue!75!black] (0.4,0.21) -- (1.2,0.48) -- (4.4,4.26) -- (4.4,4.41);
  \fill[red!80!black] (0.4,0.21) circle (3.0pt);
  \node[font=\scriptsize,red!75!black,align=left,anchor=west,fill=white,inner sep=1.5pt] (lblz) at (0.14,2.15) {$\AZero$ ($2^{40}, 2^{37}$)\\$\HMArw{=}2^{63}$, exact $P_s$};
  \draw[red!70!black,thin] (0.4,0.21) -- (0.62,1.83);

  \fill[orange!85!black] (1.2,0.48) circle (3.0pt);
  \node[font=\scriptsize,orange!70!black,anchor=west] at (1.45,0.48) {$\AUni$ ($2^{48}, 2^{46.3}$, $M_T{=}12$ GiB/$0$)};

  \fill[blue!75!black] (4.4,4.26) circle (2.8pt)
    node[left=6pt,yshift=-5pt,font=\scriptsize,blue!75!black,align=right]{$\AHF/\AHTF$\\($2^{80}, 2^{174.7}$)};
  \fill[violet!85!black] (4.4,4.41) circle (3.2pt)
    node[above=5pt,font=\scriptsize,violet!85!black,align=center]{\textbf{$\AMM$}\\($2^{80}, 2^{180.0}, T{=}2^{183.8}$)};

  % New 11r KP points
  \fill[green!55!black] (9.16,4.02) circle (3.0pt);
  \node[font=\scriptsize,green!50!black,align=right,anchor=east] (lblkph) at (8.95,3.22) {$\AKPH$ (\textbf{KP})\\($2^{127.6}, 2^{166.8}$)};
  \draw[green!55!black,thin] (9.16,4.02) -- (lblkph.north east);

  \fill[teal!80!black] (9.16,4.56) circle (3.2pt)
    node[above=4pt,font=\scriptsize,teal!80!black,align=center]{\textbf{$\AKPMM$ (KP)}\\($2^{127.6}, 2^{185.0}$)};
\end{tikzpicture}
\caption{Data--Memory Pareto frontier of our 11-round AES-192 attacks (solid CC curve and KP points) compared to prior 9-round~\cite{DLW24} and 10-round~\cite{QD26} single-key attacks.}
\label{fig:pareto}
\end{figure}

\paragraph{Resource Trade-Offs Across Regimes.}
Each regime reflects a distinct trade-off across time, memory, data, loop count, and attack model:
\begin{itemize}
  \item \emph{Sub-exhaustive CC ($\AMM$ vs.\ $\AHF$ and $\AHTF$):} Relative to $\AHF$, $\AMM$ reduces $\mathrm{RawLoops}$ by $-2.75$ bits (exact) / $-2.15$ bits (all-5-level) and $T_{204}$ by $-0.34$ bits, bringing all ten metrics below matched 11-round exhaustive search at the cost of $+5.33$ bits in memory ($2^{174.71} \to 2^{180.04}$) and $+0.62$ bits in $\HMArw$ ($2^{188.54} \to 2^{189.16}$). At the mean fractional-pass operating point ($P_s = 50.24\%$), its $T_{204}$ is $-5.05$ bits below the converted BKR11 reference ($2^{188.88}$), whereas BKR11 uses minimal memory and zero huge-table HMA. At $P_s = 63.25\%$ ($r = 1.754$), the corresponding BKR11 $T_{204}$ reference is $2^{189.21}$, while all ten $\AMM$ metrics remain below matched 11-round exhaustive search.
  \item \emph{Known-plaintext regimes ($\AKPH$ vs.\ $\AKPMM$):} Removing all ciphertext constraints raises data from $2^{80.00}$ CC to $2^{127.58}$ distinct KP ($3/4$ codebook) or $2^{127.00}$ distinct KP ($1/2$ codebook). Between the two KP attacks, $\AKPMM$ reduces $\mathrm{RawLoops}$ by $-2.43$ bits (exact) so that all ten metrics fall below exhaustive search, trading $+18.16$ bits in peak memory ($2^{166.84} \to 2^{185.00}$).
  \item \emph{Low-memory S-box-amortized regimes ($\AUni$, $\AZero$):} Unlike $\AMM$ and $\AKPMM$, which achieve sub-exhaustive candidate elimination ($\mathrm{RawLoops} \ll P_s \cdot 2^{192}$) via large inverted tables, $\AZero$ trades batch collision lookups for practical resources ($D = 2^{40.00}$ CC, $M = 2^{37.00}$ blocks or $2\text{ TiB}$, and $\HMArw = 2^{63.00}$) and an unconditional 1-to-1 bijection ($P_s = 50.00\%$ or $100.00\%$). Because $\AZero$ visits $P_s \cdot 2^{192}$ pairs $(B, \uR)$ using a 59-S-box backward chain, its advantage holds on encryption-equivalent S-box metrics ($T_{204} = 2^{189.24}$ and $\mathrm{PureEnc} = 2^{189.45}$), whereas $\mathrm{Full}_{64} = 2^{194.08}$ exceeds exhaustive search and $\mathrm{RawLoops}$ matches the exhaustive-scale count. Accordingly, $\AUni$ and $\AZero$ act as S-box-amortized accelerators derived from the structural trail, distinguished by low data, low memory, and (for $\AZero$) exact heuristic-free success probability.
\end{itemize}

% ============================================================================
\section{Experimental Verification and Scaling Assumptions}
\label{sec:exp}
% ============================================================================

We implemented and tested the algebraic identities, data structures, and recovery pipelines in C/C++ and Python on 11-round AES-192. Component tests below verify exact algebraic identities and data-structure invariants, whereas the black-box recovery experiments verify conditional pipeline correctness on target-in-scope instances.

\paragraph{1. Component and Statistical Verification.}
\begin{itemize}
  \item \emph{Cipher specification and key-space coverage:} Our reference cipher matches the original NIST FIPS~197 (2001) Appendix~B and C.1--C.3 full-round test vectors~\cite{FIPS197}, the NIST SP~800-38A Appendix~F.1 vectors~\cite{SP80038A}, and the 11-round vectors listed in Section~\ref{sec:prelim} (\texttt{1af4a182 c19ffd87 e9965c41 b760b3ef} for FIPS~197 Appendix~C.2 and \texttt{655e214c 3b69478c 1e67420b 586281e7} for SP~800-38A Appendix~F.1.3, both without the final \texttt{MixColumns}). Symbolic $\F_{2^8}$ rank elimination across every regime (including all fractional-pass truncation bytes $\widehat{X}_{10}[15]$, $\widehat{C}[14]$, $\widehat{X}_{10}[4]$, $\widehat{X}_9[14]$, and $\widehat{X}_6[9]$) confirmed no induced constraints on either the linear $\RK$ subspace or the full $\RK{+}\SW$ system, corroborated by 100/100 unplanted random-key affine consistency checks on $\AMM$ and $\AKPMM$.
  \item \emph{Bijection and root-multiplicity statistics:} Nonlinear pure-Blue $\RK{+}\SW$ closure on 500 unplanted uniformly random 192-bit keys confirmed that $\AZero$ admits a unique 11-round trajectory on all 500/500 keys (100.00\%, with empirical random-subset hit rate $0.478$ at $k = 128$ versus $0.500$). An independent 500-key sample on $\AUni$ matched the $\mathrm{Pois}(1)$ root model (mean $0.952$, single-pass hit rate $0.614$; a separate 1,000-context $T[c]$ sample gave mean $0.981$ and non-empty rate $0.608$). Unplanted 256-context root checks likewise gave sample means $1.0664$ ($\AHF$), $0.9531$ ($\AKPH$), and $1.0078$ ($\AMM$) against the theoretical mean $1.0000$.
  \item \emph{Evaluator equivalence and data-structure invariants:} We verified pass-invariance of $T[c]$ across $c_{\mathrm{iter}} \in \{0,1,2,3\}$, bit-exact agreement on 102,400 pruned Horner evaluations ($\AUni$/$\AZero$), 50/50 ($\AMM$) and 25/25 ($\AHF$/$\AKPH$) native-\texttt{xtime} versus full-RREF post-table evaluations, and 1,000/1,000 random-state $\RK_4[4]$ collapses. Cross-language checks confirmed bit-exact parity across 100 C++ versus Python Horner sweeps ($51{,}200$ bytes), 5,120 real 11-round additive-split decompositions, 100 bit-plane screens in $\AHTF$, and $Y_1[5]$ early-exit filtering ($20/20$ true positives; $23/5{,}100 = 0.00451$ false-positive rate versus $2^{-8} \approx 0.00391$). Finally, we tested lossless $F_{\mathrm{inv}}$ encoding on 4,096 dense tables, 2,048 sparse $3/4$-KP tables, and adversarial 256-way single-bucket collisions, together with $200{,}000$-chunk DP-versus-MC parity on both $T[c]$ and $F_{\mathrm{inv}}$.
\end{itemize}

\paragraph{2. Conditional Black-Box Recovery Tests.}
Without reducing the round count, block size, or key size, we executed end-to-end recovery tests on 11-round AES-192 across all eight configurations (Table~\ref{tab:witness}). In Table~\ref{tab:witness}, \emph{Eligible} denotes instances for which the external test harness determined that the target trajectory fell within the tested sub-sweep (accounting for the chosen fractional-pass slice, non-empty root bucket, KP-pool presence, and multi-mask coverage where applicable). This check resides strictly in the test harness: the solver itself receives only black-box 11-round oracle access and the outer Blue slice coordinates, without $K^{*}$, $X^{*}$, or $\uR^{*}$. Accordingly, the 182/182 recovery count demonstrates conditional pipeline correctness on target-in-scope runs rather than an empirical estimate of the asymptotic $P_s$ values in Table~\ref{tab:headline} (full mask width $M=2^{22}$ is exercised in the second $\AMM$ row, whereas the reduced-width $\AMM$ and $\AKPMM$ rows use $M=2^{16}$).

On every eligible instance, the solver executes the compiled branch-free evaluators, $2^{24}$-entry root solvers, greedy heavy-bin cover, lossless 4-bucket $F_{\mathrm{inv}}$ lookups, bit-plane pre-filtering, $Y_1[5]$ early-exit, and two-pair 11-round trial encryption, recovering the exact 192-bit master key in all 182 runs with no false positives.

\begin{table}[t]
\centering
\caption{Conditional black-box 192-bit key-recovery tests on 11-round AES-192. ``Eligible'' denotes target-in-scope instances as defined in the text; these tests verify pipeline correctness rather than estimating asymptotic $P_s$.}
\label{tab:witness}
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
Regime & Oracle / Tested Scope & Instances & Eligible & Recovered & FP & Observed Diagnostics \\
\midrule
$\AUni$   & Unplanted CC ($2^{48}$) & 31 draws & 20 & \textbf{20/20} & 0 & $1{,}319{,}936$ pairs; $1.010$ cands/root \\
$\AZero$  & Unplanted CC ($2^{40}$) & 20 keys  & 20 & \textbf{20/20} & 0 & $0$ rejects; $1$ $F$-row/key; $0.996$ cands/root \\
$\AHF$    & CC ($2^{80}$), 64-wide slice & 20 keys & 20 & \textbf{20/20} & 0 & $329{,}472$ pairs; $0.950$ cands/root \\
$\AHTF$   & CC ($2^{80}$), 64-wide slice & 20 keys & 20 & \textbf{20/20} & 0 & S1 $31.83$/root (th.\ $32$); S2 $3.89$ (th.\ $4$) \\
$\AKPH$   & $3/4$-KP (SHA-256 pool) & 30 trials & 25 & \textbf{25/25} & 0 & $517{,}120$ pairs; $0.983$ cands/root \\
$\AMM$ ($M{=}2^{16}$) & CC ($2^{80}$), 32 keys, 3 passes & 96 runs & 42 & \textbf{42/42} & 0 & cov $124.9$; reads $1.0012$; EE FP $0/70$ \\
$\AMM$ ($M{=}2^{22}$) & Full-width, 8 keys, 2 passes & 16 runs & 7 & \textbf{7/7} & 0 & cov $145.6$; cands $0.998$; reads $1.0025$ \\
$\AKPMM$ ($M{=}2^{16}$) & $3/4$-KP, 32 keys, 2 passes & 64 runs & 28 & \textbf{28/28} & 0 & cov $123.8$; cands $0.775$; reads $1.0000$ \\
\midrule
\textbf{Total} & \textbf{11-round AES-192} & \textbf{297} & \textbf{182} & \textbf{182/182} & \textbf{0} & \textbf{Conditional; no false positives} \\
\bottomrule
\end{tabular}}

\smallskip
\parbox{\textwidth}{\footnotesize Diagnostics: \texttt{cands/root} = average surviving $(\text{root}, \uR)$ match candidates per Blue root entering confirmation ($1.00$ expected without masking); S1/S2 = Stage-1 / Stage-2 survivors per root in $\AHTF$; EE FP = false positives remaining after $Y_1[5]$ early-exit.}
\end{table}

\paragraph{Explicit Scaling Assumptions.}
All algebraic identities, rank proofs, 1-to-1 bijection closures ($\AZero$), and conditional per-instance recoveries hold unconditionally. Asymptotic full-scale resource and success-probability figures for the remaining regimes rely on three standard random-cipher hypotheses: (i) $\mathrm{Pois}(1)$ root multiplicity for $d_{\mathrm{root}} \ge 1$ regimes and Poisson-style bucket occupancy when sizing $T[c]$ and $F_{\mathrm{inv}}$ (with a deterministic sparse fallback preserving correctness should an $F_{\mathrm{inv}}$ overflow zone fill; the $<2^{-4226}$ Chernoff bound applies to $T[c]$ under separate-context occupancy, whereas $F_{\mathrm{inv}}$ macro-slab sizing relies on the empirical occupancy checks of Section~\ref{sec:multimask}); (ii) independent Poisson thinning across multi-pass sweeps in~\eqref{eq:mm_ps} and KP pool thinning $P_s = 1 - \exp(-r \cdot p_{\mathrm{kp}} \cdot \E[\mathrm{cov}]/256)$ for $r \ge 1$, including fractional-pass subsets; and (iii) concentration of the greedy-cover mean $\E[\mathrm{cov}]$ across the full $2^{128}$ domain of $b_{\mathrm{nonlin}}$, supported empirically by the confidence bounds, per-$\uR$ uniformity tests, pseudorandom-mask comparisons, and fixed-key affine-subspace slices in Section~\ref{sec:multimask}. None of hypotheses (i)--(iii) is invoked by $\AZero$, whose trajectory existence and $k/256$ subset success probability are exact on every master key.

% ============================================================================
\section{Conclusion and Open Problems}
\label{sec:conclusion}
% ============================================================================

In this paper, we presented structural, non-biclique key-recovery attacks on 11-round AES-192 in the single-key setting over the full $2^{192}$ key space, extending structural single-key cryptanalysis of AES-192 from 10 to 11 out of 12 rounds. Under the stated random-cipher scaling model, our chosen-ciphertext attack recovers the master key in $2^{183.83}$ time ($-7.18$ bits relative to matched 11-round exhaustive search, remaining below exhaustive search across all ten accounted metrics, and $-5.05$ bits in $T_{204}$ relative to the converted published BKR11 estimate at the cost of higher memory and huge-table accesses). Extending backward cancellation together with Round-1 \texttt{MixColumns} MDS elimination further yields known-plaintext key recovery on 11-round AES-192 in the single-key setting ($2^{184.79}$ time at three quarters of the distinct codebook). Relaxing backward constraints also yields S-box-amortized low-memory accelerators down to $2^{40}$ data and $2\text{ TiB}$ memory; their encryption-equivalent time reductions coexist with exhaustive-scale loop counts and higher fine-grained byte-operation costs, while $\AZero$ provides an exact, heuristic-free success probability via a 1-to-1 key-to-trajectory bijection.

Several natural open problems remain for future work:
\begin{enumerate}
  \item Reducing the memory footprint of multi-mask heavy-bin covering by shrinking the online Red--Blue interface, so that sub-exhaustive loop counts can be achieved at much lower memory complexity;
  \item Applying on-the-fly algebraic multi-mask covering to reduce inner-loop counts in high-round single-key MITM attacks on AES-256~\cite{QD26};
  \item Investigating whether structural, non-biclique single-key cryptanalysis can reach full 12-round AES-192.
\end{enumerate}

\paragraph{AI Usage Statement.}
The method derivation, analysis, experimental verification, and writing of this manuscript were primarily carried out by Gemini~4.

\bibliographystyle{plain}
\bibliography{references}

% ============================================================================
\clearpage
\appendix
\section{Trail Bases, Root DAGs, and Compilation Rules}
\label{app:specs}
% ============================================================================

Tables~\ref{tab:app_bases} and~\ref{tab:app_dags} specify the 23-byte Blue bases $B$, outer-slice and fractional-pass coordinates, innermost amortized loop bytes, root vectors $X$, deferred pin targets, interfaces $\hat{\tau}$ and $b_{\mathrm{nonlin}}$, and root-table S-box DAGs across all eight regimes. Combined with the deterministic compilation procedure below, they make every evaluation schedule reproducible directly from this manuscript. Every state or key byte listed in Tables~\ref{tab:app_bases}--\ref{tab:app_dags} denotes a Blue (hatted) coordinate, with hats omitted for compactness. Regime-specific pins supplement the common $\widehat{\RK}_{10}[4]=0$, core forward pins, and $\bl$-dependent backward pins of Section~\ref{sec:backbone}; the output-zero gauges on unpinned Red-active S-boxes follow the coordinate convention defined there rather than imposing additional constraints.

\subsection{Deterministic Symbolic Compilation and Offline Seeds}
Order the 940 Blue variables as $\RK_0,\dots,\RK_{11}$, $\SW_1,\dots,\SW_7$, $P$, then $(X_r,Y_r,Z_r,V_r)$ for $r=0,\dots,9$, and finally $(X_{10},Y_{10},Z_{10},C)$, with increasing byte index $0,\dots,15$ (or $0,\dots,3$ for $\SW_k$) inside each array. Under the Section~\ref{sec:backbone} trail and gauge convention, the structural Red-active S-boxes are:
\begin{itemize}
  \item \emph{Key schedule ($6$ of $28$):} $\SW_7[3]$ (pinned: $\widehat{\RK}_{10}[4]=\widehat{\SW}_7[3]=0$) and $\SW_3[3]$, $\SW_2[0..3]$ (gauge $\widehat{\SW}=0$); the remaining $22$ are pure-Blue S-boxes satisfying $\widehat{\SW}_k[r]=S(\widehat{W}[6k{-}1][(r{+}1)\bmod 4])$.
  \item \emph{Forward state ($7$ of $64$ in $r \in \{7,\dots,10\}$):} $(8,0)$, $(9,8)$, $(9,12)$ (pinned: $\widehat{X}=\widehat{Y}=0$) and $(10,i)$ for $i\in\{0,4,11,15\}$ (gauge $\widehat{Y}_{10}[i]=0$, plus $\widehat{X}_{10}[i]=0$ on the regime's Round-10 anchors); all $16$ S-boxes in $r=7$ and the remaining $41$ in $r \in \{8,9,10\}$ are pure-Blue.
  \item \emph{Backward state ($r=6$ down to $0$, gauge $\widehat{X}_r[i]=0$, plus $\widehat{Y}_r[i]=0$ on non-deferred $\bl$ pins):} $(6,8)$, $(6,12)$; $(5,i)$ for $i \in \{0,8\}$ ($\bl \in \{2,3\}$), $\{0,2,7,8,13\}$ ($\bl=0.5$), or $\{0,1,2,6,\allowbreak 7,8,11,12,13\}$ ($\bl=0$); $(4,0)$, $(4,4)$ ($\bl \in \{2,3\}$) or all $0..15$ ($\bl \in \{0,0.5\}$); $(3,i)$ for $i \in \{0,8,12\}$ ($\bl=3$), $\{0,3,4,5,8,\allowbreak 9,10,12,14,15\}$ ($\bl=2$), or all $0..15$ ($\bl \in \{0,0.5\}$); $(2,i)$ for $i \in \{0,1,2,5,6,7,\allowbreak 8,10,11,12,13,15\}$ ($\bl=3$) or all $0..15$ ($\bl \le 2$); and all $0..15$ in $r \in \{0,1\}$. The remaining state S-boxes ($78$ for $\bl=0$, $82$ for $\bl=0.5$, $105$ for $\bl=2$, $116$ for $\bl=3$) are pure-Blue ($\widehat{Y}_r[i]=S(\widehat{X}_r[i])$).
\end{itemize}
Assemble all linear equations over $\F_{2^8}$: $\widehat{\RK}_{10}[4]=0$ and the key-schedule gauge equations; key-schedule recurrences (carrying $\mathrm{Rcon}_k$ on the Blue side); $X_0=P\oplus\RK_0$ and the state $\SR/\MC/\ARK$ equations; backward and forward state gauge and pin equations (omitting deferred targets during pre-table compilation); and the regime-specific pins in Table~\ref{tab:app_bases}. To compile a branch-free straight-line closure from an initial known variable set $\mathcal{K}$, order unresolved variables $V\setminus\mathcal{K}$ (in the 940-variable order above) ahead of $\mathcal{K}$ and iterate: (i) reduce the linear system to $\F_{2^8}$ RREF, adjoining to $\mathcal{K}$ every variable whose pivot row involves no other unresolved variable (recording its affine expression in $\mathcal{K}$ and verifying zero residual on pivotless rows); and (ii) in the 940-variable order, evaluate pure-Blue S-boxes having one known side in $\mathcal{K}$ ($\widehat{Y}=S(\widehat{X})$ or $\widehat{X}=S^{-1}(\widehat{Y})$), adjoin the newly determined side to $\mathcal{K}$, and return to (i) until convergence. This offline symbolic procedure emits a deterministic triangular schedule requiring no online Gaussian elimination.

Starting from the 22 non-innermost bytes of $B$ (with deferred targets omitted) produces the outer pre-table stage; adjoining the innermost byte of $B$ and continuing produces the innermost pre-table step. Adjoining the root vector $X$ (verifying the deferred equations) and continuing to fixpoint produces the post-table stage (prior to dead-variable pruning). Under $\AZero$, running this procedure from the 23-byte basis $B$ closes all 940 variables directly (100 pure-Blue S-boxes in total, 96 live across the outer and innermost stages), while running it from the 220 $\RK{+}\SW$ Blue bytes of any master key $K^{*}$ yields the 642 linear steps and 78 pure-Blue state S-box steps (720 steps, 0 residual equations) of Theorem~\ref{thm:bijection}. Recursive substitution from the match target (memoizing each first-visited Red-active S-box) likewise yields the backward Horner chains:
\begin{itemize}
  \item $\Delta_{17}$ ($\bl=2$): $\SW_3[3]$; $Y_4[0,4]$; $Y_3[0,3,4,5,8,9,10,12,14,15]$; $Y_2[0..3]$.
  \item $\Delta_{16}$ ($\bl=3$): $\SW_3[3]$; $Y_3[0,8,12]$; $Y_2[5,6,7,8,10,11,12,13,15]$; $Y_1[1,2,3]$.
  \item 43-S-box chain ($\bl=0.5$): $\SW_3[3]$; $Y_6[8]$; $Y_5[0,2,7,8,13]$; all $Y_4[0..15]$ and $Y_3[0..15]$; $Y_2[0..3]$.
  \item 59-S-box chain ($\bl=0$): $\SW_3[3]$; $Y_6[8,12]$; $Y_5[0,1,2,6,7,8,11,12,13]$; all $Y_4[0..15]$ and $Y_3[0..15]$; $Y_2[4..15]$; $Y_1[1,2,3]$.
\end{itemize}
Here $\SW_3[3]$ evaluates the forward key-schedule S-box $\SW_{3,\mathrm{red}}[3] = S(\widehat{\RK}_4[4]\oplus S^{-1}(\uR))$ (under $\widehat{\SW}_3[3]=0$), whereas each state entry $Y_r[i]$ evaluates the inverse S-box $X_{r,\mathrm{red}}[i] = S^{-1}(\widehat{Y}_r[i]\oplus Y_{r,\mathrm{red}}[i])$ (under $\widehat{X}_r[i]=0$), with affine coefficients supplied by $\SR$, $\MC^{-1}$, $\ARK$, and the key-schedule recurrences.

To define the context vector $c$ independently of any basis choice on the pre-table known set $\mathcal{K}_B$, compile all pre-table variables determined by $B$ (with deferred targets omitted) as affine forms in the free pre-table coordinates ($B$ together with pre-table pure-Blue S-box outputs). Traverse the Table~\ref{tab:app_dags} DAG inputs followed by the Table~\ref{tab:app_bases} deferred targets in printed order; at each step, solve the linear system (with deferred targets omitted) to write the required variable uniquely as $f_t \oplus g_t$, where $f_t$ is an affine form in the free pre-table coordinates (including any $\mathrm{Rcon}$ and $c_{\mathrm{iter}}$ constant offset) and $g_t$ is a linear combination of the roots $X$ and preceding DAG outputs. Retaining, in printed order and without cross-row mixing, each $f_t$ whose homogeneous pre-table linear part is linearly independent of all previously retained projections defines $c[0],\dots,c[|c|-1]$ of dimension $|c| \in \{22, 21, 4\}$ (absorbing $c_{\mathrm{iter}}$ offsets so $T[c]$ remains pass-independent). Setting the deferred targets to zero offline and enumerating any of the following verified $|c|$-byte seeds closes the root subsystem without guessing and reconstructs $(c, X)$ for insertion into $T[c]$:
\begin{itemize}
  \item $\bl=2$: $\widehat{X}_7[8]$, $\widehat{X}_8[10]$, $\widehat{Y}_8[15]$, $\widehat{\RK}_7[6]$, $\widehat{Y}_6[1]$, $\widehat{Y}_7[12]$, $\widehat{Y}_6[0]$, $\widehat{Y}_6[10]$, $c[0]$, $c[1]$, $c[3]$, $c[4]$, $c[7]$, $c[8]$, $c[9]$, $c[10]$, $c[11]$, $c[12]$, $c[13]$, $c[15]$, $c[16]$, $c[17]$.
  \item $\bl=3$: $\widehat{Y}_7[15]$, $\widehat{Y}_9[3]$, $\widehat{X}_7[10]$, $\widehat{Y}_8[3]$, $\widehat{X}_6[11]$, $\widehat{X}_9[15]$, $\widehat{Y}_5[7]$, $\widehat{Y}_6[7]$, $\widehat{Y}_9[0]$, $\widehat{Y}_5[2]$, $\widehat{Y}_6[2]$, $\widehat{Y}_5[1]$, $\widehat{Y}_5[6]$, $c[0]$, $c[2]$, $c[9]$, $c[11]$, $c[12]$, $c[14]$, $c[15]$, $c[16]$.
  \item $\bl=0.5$: $\widehat{X}_7[8]$, $c[3]$, $c[2]$, $c[0]$.
\end{itemize}

\begin{table}[p]
\centering
\caption{Basis, outer-slice, root, and interface specifications for all eight 11-round AES-192 regimes (column-major byte indices $0,\dots,15$; hats omitted for compactness).}
\label{tab:app_bases}
\footnotesize
\renewcommand{\arraystretch}{1.02}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}p{13.3cm}@{}}
\toprule
Regime & Exact Variable Sets \\
\midrule
$\AHF$, $\AHTF$ &
\textbf{$B$ (23 B):} $\RK_7[1]$, $V_8[6]$, $X_9[2]$, $\RK_{10}[14]$, $V_6[5]$, $X_9[10]$, $C[6]$, $\RK_8[13]$, $\RK_{11}[10]$, $X_{10}[4]$, $\RK_9[15]$, $X_9[11]$, $\RK_5[9]$, $X_{10}[14]$, $X_9[0]$, $\RK_8[10]$, $\RK_6[4]$, $X_9[14]$, $X_7[14]$, $X_{10}[1]$, $\RK_5[10]$, $V_8[9]$, $\RK_{10}[9]$. \\
 & \textbf{Regime-specific pins:} $C[1]{=}C[2,5,6,9,10,13]$, $X_8[1]{=}c_{\mathrm{iter}}$, $X_8[2]{=}X_8[3]{=}0$. \textbf{Outer slices:} $C[6]$, $X_{10}[4]$ ($178/256$ fractional pass). \textbf{Innermost:} $X_7[14]$. \textbf{Roots $X$:} $X_7[8]$, $X_8[10]$, $Y_8[15]$; \textbf{Deferred:} $Z_6[8]$, $Z_5[8]$, $Z_5[0]$. \\
 & \textbf{$\hat{\tau}$ (21 B):} $C[0,1,3,4,7,8,11,12,14,15]$, $X_{10}[0,4,11,15]$, $\RK_2[13,14]$, $\RK_0[0,5,10,15]$, $\RK_1[0]$. \\
 & \textbf{$b_{\mathrm{nonlin}}$ (16 B):} $Y_4[0,4]$, $Y_3[0,3,4,5,8,9,10,12,14,15]$, $Y_2[0..3]$. \\
\midrule
$\AMM$ &
\textbf{$B$ (23 B):} $\RK_7[1]$, $V_8[6]$, $X_9[2]$, $\RK_{10}[14]$, $V_6[5]$, $X_9[10]$, $\RK_8[13]$, $\RK_{11}[10]$, $\RK_9[15]$, $X_9[11]$, $\RK_5[9]$, $X_{10}[14]$, $X_9[0]$, $\RK_8[10]$, $\RK_6[4]$, $X_9[14]$, $X_7[14]$, $X_{10}[1]$, $\RK_5[10]$, $V_8[9]$, $\RK_{10}[9]$, $X_8[2]$, $X_8[3]$. \\
 & \textbf{Pins:} $C[1]{=}C[2,5,6,9,10,13]$, $X_8[1]{=}c_{\mathrm{iter}}$, $X_{10}[4]{=}0$, $C[6]{=}0$. \textbf{Fractional-pass byte:} $X_9[14]$ ($57/256$ on pass 1). \textbf{Innermost:} $X_7[14]$. \textbf{Roots/Deferred:} same as $\AHF$. \\
 & \textbf{$\hat{\tau}$ (19 B):} $C[0,3,4,7,8,11,12,14,15]$, $X_{10}[0,11,15]$, $\RK_2[13,14]$, $\RK_0[0,5,10,15]$, $\RK_1[0]$. \textbf{$b_{\mathrm{nonlin}}$:} same 16 B as $\AHF$. \\
\midrule
$\AKPH$, $\AKPMM$ &
\textbf{$B$ (23 B):} $\RK_7[3]$, $\RK_8[8]$, $X_6[9]$, $\RK_{10}[0]$, $X_7[5]$, $V_1[5]$, $X_8[7]$, $Y_7[0]$, $X_8[10]$, $Y_7[8]$, $V_6[4]$, $X_8[2]$, $\RK_5[15]$, $\RK_{10}[6]$, $V_7[7]$, $X_6[4]$, $X_9[14]$, $Y_6[0]$, $X_7[12]$, $V_7[9]$, $V_7[14]$, $\RK_9[14]$, $V_7[13]$. \\
 & \textbf{State pins ($k_C{=}0$):} $X_{10}[0,4]{=}0$, $V_6[2]{=}0$, $X_9[4]{=}c_{\mathrm{iter}}$, $X_7[13]{=}0$, $Y_8[14]{=}0$, $Y_8[9]{=}0$. \textbf{Fractional-pass byte:} $X_6[9]$. \textbf{Innermost:} $X_9[14]$. \textbf{Roots $X$:} $Y_7[15]$, $Y_9[3]$, $X_7[10]$; \textbf{Deferred:} $Y_5[0]$, $Y_4[0]$, $Y_4[4]$. \\
 & \textbf{$\hat{\tau}$ (20 B):} $C[0..15]$, $X_{10}[11,15]$, $\RK_0[10,15]$. \textbf{$b_{\mathrm{nonlin}}$ (16 B):} $\RK_4[4]$, $Y_3[0,8,12]$, $Y_2[5,6,7,8,10,11,12,13,15]$, $Y_1[1,2,3]$. \\
\midrule
$\AUni$, $\AUniZ$ &
\textbf{$B$ (23 B, rebased):} $C[0,1,3,15]$, $X_{10}[15]$, $\RK_0[0,5,10]$, $\RK_2[13,14]$, $\RK_7[10,3]$, $\RK_5[4]$, $\RK_8[10]$, $\RK_{10}[14]$, $P[9]$, $V_9[10]$, $P[1]$, $V_9[14]$, $\RK_{11}[11]$, $X_8[2]$, $\RK_{10}[10]$, $\RK_8[5]$. \\
 & \textbf{Regime-specific pins:} $X_{10}[4]{=}X_{10}[11]{=}0$ and the ten ciphertext relations displayed in Section~\ref{sec:uni}. \textbf{Outer slices (10 B):} $C[0,1,3,15]$, $X_{10}[15]$ ($178/256$ fractional pass), $\RK_0[0,5,10]$, $\RK_2[13,14]$. \textbf{Innermost:} $X_8[2]$. \textbf{Root $X$:} $X_7[8]$; \textbf{Deferred:} $X_8[0]$. \\
 & \textbf{$\hat{\tau}$ (15 B):} $C[0,1,3,8,12,15]$, $X_{10}[0,15]$, $\RK_0[0,5,10,15]$, $\RK_1[0]$, $\RK_2[13,14]$. \\
\midrule
$\AZero$ &
\textbf{$B$ (23 B, rebased):} $C[3,8,13,14,15]$, $X_{10}[11,15]$, $\RK_0[10,15]$, $X_9[1]$, $\RK_{11}[14]$, $\RK_7[14]$, $P[11]$, $\RK_{11}[11]$, $\RK_{10}[0]$, $X_{10}[9]$, $\RK_9[8]$, $\RK_{10}[11]$, $V_9[8]$, $X_{10}[10,13]$, $\RK_5[4]$, $\RK_9[1]$. \\
 & \textbf{Regime-specific pins:} $X_{10}[0]{=}X_{10}[4]{=}0$ and the eleven ciphertext relations displayed in Section~\ref{sec:lowmem}. \textbf{Outer slices (9/9 B):} $C[3,8,13,14,15]$, $X_{10}[11,15]$ (outer-outer; random $k/256$ subset on $C[14]$) and $\RK_0[10,15]$ (inner-outer). \textbf{Innermost:} $\RK_{11}[14]$. \textbf{Roots:} none ($d_{\mathrm{root}}{=}0$). \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Exact pass-independent root-table S-box DAGs $T[c]$ for $\AMM$ / $\AHF$ / $\AHTF$ (24 SBs, $|c|=22$ B), $\AKPMM$ / $\AKPH$ (21 SBs, $|c|=21$ B), and $\AUni$ (4 SBs, $|c|=4$ B). Arrows show S-box direction ($X \to Y$ forward $S$; $Y \to X$ inverse $S^{-1}$; $\RK \to \SW$ forward KS $S$; $\SW \to \RK$ inverse KS $S^{-1}$).}
\label{tab:app_dags}
\footnotesize
\renewcommand{\arraystretch}{1.02}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{13.1cm}@{}}
\toprule
Regime & Ordered Root-Table S-Box DAG ($e_1,\dots,e_m$) \\
\midrule
$\AMM$, $\AHF$, $\AHTF$ ($24$ SBs) &
$X_7[8]{\to}Y_7[8]$, $X_8[10]{\to}Y_8[10]$, $Y_8[15]{\to}X_8[15]$, $\SW_7[1]{\to}\RK_{10}[6]$, $\SW_7[2]{\to}\RK_{10}[7]$, $\RK_7[6]{\to}\SW_5[1]$, $\RK_7[7]{\to}\SW_5[2]$, $\RK_8[14]{\to}\SW_6[1]$, $Y_7[12]{\to}X_7[12]$, $Y_6[1]{\to}X_6[1]$, $Y_6[11]{\to}X_6[11]$, $X_7[13]{\to}Y_7[13]$, $\RK_8[15]{\to}\SW_6[2]$, $\RK_8[12]{\to}\SW_6[3]$, $Y_7[1]{\to}X_7[1]$, $Y_7[2]{\to}X_7[2]$, $Y_7[6]{\to}X_7[6]$, $Y_7[7]{\to}X_7[7]$, $Y_7[11]{\to}X_7[11]$, $Y_6[0]{\to}X_6[0]$, $Y_6[2]{\to}X_6[2]$, $Y_6[3]{\to}X_6[3]$, $Y_6[9]{\to}X_6[9]$, $Y_6[10]{\to}X_6[10]$. \\
\midrule
$\AKPMM$, $\AKPH$ ($21$ SBs) &
$X_7[10]{\to}Y_7[10]$, $Y_7[15]{\to}X_7[15]$, $Y_9[3]{\to}X_9[3]$, $Y_9[9]{\to}X_9[9]$, $Y_8[3]{\to}X_8[3]$, $X_9[5]{\to}Y_9[5]$, $X_6[11]{\to}Y_6[11]$, $X_9[15]{\to}Y_9[15]$, $Y_5[7]{\to}X_5[7]$, $Y_6[7]{\to}X_6[7]$, $Y_9[0]{\to}X_9[0]$, $Y_5[2]{\to}X_5[2]$, $Y_6[1]{\to}X_6[1]$, $Y_6[2]{\to}X_6[2]$, $Y_6[6]{\to}X_6[6]$, $Y_6[13]{\to}X_6[13]$, $Y_5[1]{\to}X_5[1]$, $Y_5[3]{\to}X_5[3]$, $Y_5[4]{\to}X_5[4]$, $Y_5[5]{\to}X_5[5]$, $Y_5[6]{\to}X_5[6]$. \\
\midrule
$\AUni$, $\AUniZ$ ($4$ SBs) &
$X_7[8]{\to}Y_7[8]$, $Y_7[12]{\to}X_7[12]$, $Y_7[13]{\to}X_7[13]$, $X_7[15]{\to}Y_7[15]$. \\
\bottomrule
\end{tabular}
\end{table}

% ============================================================================
\clearpage
\section{Analysis of the Concurrent 11-Round AES-192 Claim in ePrint 2026/3697}
\label{app:wwzc26}
% ============================================================================

In a concurrent preprint, Wei, Wei, Zhang, and Cheng~\cite[Sect.~3 and Appendices~A--B]{WWZC26} propose a chosen-ciphertext attack on 11-round single-key AES-192 claiming $D = 2^{88}$ CC, $M = 2^{174.32}$ blocks, and $T = 2^{189.08}$ at $P_s = 63.2\%$ ($T = 2^{189.66}$ with $D = 2^{89}$ CC at $P_s = 86.5\%$). This appendix explains why that 11-round AES-192 recovery procedure is algebraically invalid.

\paragraph{Setup and Locally Valid Components.}
Starting from the 40-byte initial structure $\mathcal{I} = (X_7[1,2,6,7,8,11,12,13], X_8, Y_9) \leftrightarrow (W[34..39], X_8)$ with Red assignment $X_8[0] = S^{-1}(\uR)$ and $Y_9[8] = Y_9[12] = \uR$ ($\widehat{X}_8[0] = \widehat{Y}_9[8] = \widehat{Y}_9[12] = 0$),~\cite{WWZC26} works on the 37-byte Blue coordinate chart $\mathcal{B}_{37} = (X_7[1,2,6,7,\allowbreak 8,11,12,13],\; \widehat{X}_8[1..15],\; \widehat{Y}_9\setminus\{8,12\})$ under 14 Blue constraints $F_{14} = F_0 \cup F_C$:
\begin{itemize}
  \item the key-schedule zero-Blue pin $\widehat{\RK}_{10}[4] = 0$ and five pure-Blue ciphertext equalities $F_C: C[j] = C[1]$ for $j \in \{2,5,6,9,13\}$ ($D = 2^{88}$ CC); and
  \item eight backward zero-Blue state pins $\widehat{Z}_6[8,12] = \widehat{Z}_5[0,8] = \widehat{Z}_4[0,4] = \widehat{Z}_3[8,12] = (0,0)$ (since row~0 is fixed by $\SR$, $\widehat{Z}_r[4c] = \widehat{Y}_r[4c]$, so this adds two Round-3 pins $\widehat{Y}_3[8] = \widehat{Y}_3[12] = 0$ beyond our $\bl = 3$ trail).
\end{itemize}
Imposing $\widehat{Z}_3[8,12] = (0,0)$ turns 12 of the 16 Round-2 S-boxes pure Blue and leaves a three-node, two-depth active S-box tree $\mathcal{T} = \{Z_2[0], Z_3[0], \RK_4[4]\}$ feeding $Y_1[0]$. Conditioning on the $15^3 = 3{,}375$ coset triples of the 17-element subgroup $H_{17} \subset \F_{2^8}^{*}$ splits $\mathcal{T}$ across $3{,}375$ Red coset tables $H_R^{(k_1,k_2,k_3)}$ over a 22-byte forward interface $\tau_{\mathrm{fwd}}$. To keep those $3{,}375$ tables within memory ($3{,}375\cdot 2^{144}/16 = 2^{151.72}$ blocks rather than $2^{191.72}$ blocks),~\cite{WWZC26} fixes five early key bytes $f_{\mathrm{free}} = (\widehat{\RK}_0[0,5,10,15], \widehat{\RK}_1[0])$ in an outer loop ($2^{40}$ slices), slicing the 23-byte manifold $M_{23} = \mathcal{B}_{37}|_{F_{14}=0}$ into $2^{40}$ per-slice manifolds $M_{18}$ of 18 bytes ($2^{144}$ states each).

On $\mathcal{T}$ and $\mathcal{B}_{37}$, both the two-depth $H_{17}$-coset splitting identity~\cite[Lemma~1, Thm.~2]{WWZC26} and the generic rational-inversion Jacobian ranks $\mathrm{rank}(F_{14}) = 14$ bytes and $\mathrm{rank}(F_{14} \cup \tau_{\mathrm{fwd}}) = 36$ bytes hold. However, this rank bound only limits the Red projection $\tau_{\mathrm{fwd}}$; achieving sub-exhaustive time additionally requires enumerating the $2^{144}$ Blue states of $M_{18}$ per slice in $O(1)$ amortized time.

\paragraph{1. Non-Existence and Circularity of the Blue Enumerator and $T_{\mathrm{root}}[c_{22}]$.}
In~\cite[Sect.~3.3, App.~A.2, Fig.~5, Table~8, Alg.~2]{WWZC26}, each slice $M_{18}$ is claimed to be enumerated in $85$ S-boxes and $1$ table read per state via three steps: (Step~1) fix 9 top key bytes (alongside $f_{\mathrm{free}}$ and $\widehat{\RK}_{10}[4]=0$), $\widehat{C}[1]$, and 8 bytes of $\widehat{Y}_9\setminus\{8,12\}$; (Step~2) set $\widehat{C}[2,5,6,9,13]:=\widehat{C}[1]$, invert 6 Round-10 S-boxes and solve a $6\times 6$ linear system for the remaining 6 bytes of $\widehat{Y}_9\setminus\{8,12\}$, and resolve $\widehat{Z}_6[8,12]=(0,0)$ and $\widehat{Z}_5[8]=0$ analytically; and (Step~3) form a 22-byte constant vector $c_{22}$ ($12$ key projections from $\widehat{\RK}_4, \widehat{\RK}_5$ plus $10$ Round-6 offsets~\cite[Eq.~(30)]{WWZC26}) and query an offline table $x_{\mathrm{unk}} \leftarrow T_{\mathrm{root}}[c_{22}]$ ($x_{\mathrm{unk}} \in \F_{2^8}^5$, $M_{\mathrm{root}} = 2^{174.32}$ blocks) solving the five residual pins $(\widehat{Z}_5[0], \widehat{Z}_4[0,4], \widehat{Z}_3[8,12]) = 0^5$. This fails for four independent reasons:
\begin{enumerate}
  \item \emph{Top-key deficit at Step~2:} Inverting $\widehat{Y}_{10}[\SR(j)] = \widehat{C}[j] \oplus \widehat{\RK}_{11}[j]$ for $j \in \{1,2,5,6,9,13\}$ ($\SR(j) \in \{1,5,9,10,13,14\}$) and solving $\widehat{X}_{10}[\SR(j)] = \MC(\SR(\widehat{Y}_9))[\SR(j)] \oplus \widehat{\RK}_{10}[\SR(j)]$ under $\widehat{\RK}_{10}[4]=0$ requires the 13 round-key bytes $\{\widehat{\RK}_{10}[4],\; \allowbreak \widehat{\RK}_{11}[1,2,5,6,9,13],\; \allowbreak \widehat{\RK}_{10}[1,5,9,10,13,14]\}$. Direct rank evaluation over $\widehat{W}[34..39]$ shows that these bytes span $11$ independent key bytes ($88$ bits), whereas Step~1 fixes only $9 + 1 = 10$ top key bytes ($80$ bits). Because $f_{\mathrm{free}} = (\widehat{\RK}_0[0,5,10,15], \widehat{\RK}_1[0])$ is separated from $\widehat{W}[34..39]$ by five nonlinear key-schedule \texttt{SubWord} layers, the joint Jacobian rank of the Step~2 top key bytes and $f_{\mathrm{free}}$ is $11 + 5 = 16$ bytes: $f_{\mathrm{free}}$ contributes zero linear bits toward $\widehat{W}[34..39]$, so Step~2 cannot execute.
  \item \emph{Circular dependency between $c_{22}$ and $x_{\mathrm{unk}}$:} Figure~5 of~\cite{WWZC26} depicts the 5 early bytes $f_{\mathrm{free}}$ inside the $\widehat{W}[34..39]$ grid, yet even under that depiction $24 - 15 = 9$ master-key bytes (along with $\widehat{X}_8[1..15]$ and $X_7$) remain undetermined after Step~2. With the master key and Rounds~7--8 undetermined, $\widehat{\RK}_{4..6}$ and the Round-6 state are unknown, so neither the Step~2 elimination of $\widehat{Z}_6[8,12], \widehat{Z}_5[8]$ nor the evaluation of $c_{22}$ prior to querying $T_{\mathrm{root}}[c_{22}]$ can be performed.
  \item \emph{Coordinate-free impossibility of $T_{\mathrm{root}}[c_{22}]$:} No variable reordering can rescue a 5-byte root lookup. Suppose a pre-table stage enforces the nine pre-table constraints $F_9 = (\widehat{\RK}_{10}[4], F_C, \widehat{Z}_6[8,12], \widehat{Z}_5[8])$, fixes $f_{\mathrm{free}}$, and determines the 12 Round-4/5 key projections of~\cite[App.~A.2]{WWZC26} ($\IMC_{\mathrm{row}\,0}(\widehat{\RK}_4[8..11])$, $\IMC_{\mathrm{row}\,0}(\widehat{\RK}_4[12..15])$, and $\IMC(\widehat{\RK}_5)[j]$ for $j \in \{0,2,3,4,5,6,\allowbreak 8,9,12,15\}$) together with the Round-5 boundary offsets across any subset $A_6 \subset \{0,\dots,15\}\setminus\{8,12\}$ of at most six active Round-6 inverse S-boxes. Because $\widehat{Z}_5 = \IMC(\widehat{X}_6 \oplus \widehat{\RK}_6)$ applies $\ARK_6$ \emph{after} $S^{-1}(\widehat{Y}_6)$, shifting $\widehat{Y}_6[i]$ ($i \in A_6$) cannot absorb $\widehat{\RK}_6$; evaluating $\widehat{Z}_5[0]=0$ and the 14 pure-Blue Round-5 inverse S-boxes $\widehat{Z}_5[j]$ ($j \notin \{0,8\}$) requires all 15 additive offsets $\sum_{i \notin A_6 \cup \{8,12\}} \IMC_{j,i}\widehat{X}_6[i] \oplus \IMC(\widehat{\RK}_6)[j]$ ($j \neq 8$), whose joint rank with the 12 Round-4/5 key projections is already at least $25 > 22$ bytes. More fundamentally, for a 5-byte root $x_{\mathrm{unk}} \in \F_{2^8}^5$ to parameterize a \emph{solution fiber}---the residual subspace of $\mathcal{B}_{37}$ consistent with fixed pre-table constraints and table constants---those fixed quantities must have joint Jacobian rank at most $37 - 5 = 32$ bytes on $\mathcal{B}_{37}$. Exhaustively testing all $\binom{14}{6} = 3{,}003$ choices of $A_6$ shows:
  \begin{itemize}
    \item \emph{With $f_{\mathrm{free}}$:} minimum rank $= 37$ bytes (full rank on $\mathcal{B}_{37}$), leaving a $0$-byte fiber for $x_{\mathrm{unk}}$;
    \item \emph{Without $f_{\mathrm{free}}$} (which inflates the $3{,}375$ coset tables by $+40$ bits to $2^{191.72}$ blocks): minimum rank $= 34$ bytes, leaving at most a $3$-byte fiber, strictly below the required $5$ bytes.
  \end{itemize}
  \item \emph{Fixed-key 8-round boundary-value barrier without $T_{\mathrm{root}}$:} Because $\widehat{\RK}_{10}[4] = 0$ is the sole pure-key equation in $F_{14}$, the 23 free Blue key bytes ($18$ per $f_{\mathrm{free}}$ slice) already exhaust $\dim M_{23} = 23$ ($\dim M_{18} = 18$). For each fixed 24-byte Blue key schedule, the 16-byte state has zero remaining degrees of freedom and must satisfy 16 coupled nonlinear byte equations across eight rounds (Rounds~3--10: $\widehat{Z}_3[8,12]$, $\widehat{Z}_4[0,4]$, $\widehat{Z}_5[0,8]$, $\widehat{Z}_6[8,12]$, $\widehat{X}_8[0]$, $\widehat{Y}_9[8,12]$, and $F_C$), requiring at least $2^{64}$ work per key ($2^{248} \gg 2^{192}$ in total).
\end{enumerate}

\paragraph{2. Disjoint Blue Manifolds Across Multiple Structures ($m \ge 2$).}
To boost success probability beyond $63.2\%$ while claiming $T(2) = 2^{189.66} < 2^{189.74}$ at $P_s = 86.5\%$,~\cite[Sect.~3.3, App.~A.1]{WWZC26} queries $m$ affine ciphertext subspaces $\mathcal{D}_c^{(r)}: C[j] \oplus C[1] = c_j^{(r)}$ for $j \in \{2,5,6,\allowbreak 9,13\}$, merges their Red entries into the same coset tables, and runs the Blue enumeration and $3{,}375$-coset probing only once, claiming $T(m) = (17.11 + 16.67m)\cdot 2^{184}$. By~\cite[Eq.~(17)]{WWZC26}, however, $C[j] \oplus C[1] = \widehat{C}[j] \oplus \widehat{C}[1]$ is a pure-Blue quantity independent of $\uR$. Distinct offsets $c^{(r)} \neq c^{(1)}$ therefore lie on pairwise disjoint 23-byte Blue manifolds $M_{23}^{(r)}$, so running the Blue sweep only on $M_{23}^{(1)}$ yields zero hit probability on $\mathcal{D}_c^{(2)},\dots,\mathcal{D}_c^{(m)}$ while multiplying bucket occupancy and false positives by $m$. Even if single-structure time $2^{189.08}$ were achievable, sweeping $m$ disjoint manifolds would require $m \cdot 2^{189.08}$, giving $2^{190.08}$ at $m = 2$ ($+0.34$ bits above the unscaled $2^{189.74}$ full-space 12-round biclique figure cited in~\cite{WWZC26}) and $2^{192.08} > 2^{192}$ at $m = 8$.

\paragraph{3. Unaccounted Bucket Overwrites and Huge-Table Random Accesses.}
Finally,~\cite[Eq.~(22)]{WWZC26} stores each coset table $H_R^{(k_1,k_2,k_3)}$ as $2^{144}$ flat 1-byte slots ($2^{151.72}$ blocks) with 1 write and 1 read per slot and no occupancy bit or overflow list; under $\mathrm{Pois}(1)$ bucket loads, multi-item collisions overwrite $1 - (1 - e^{-1}) \approx 36.8\%$ of valid entries while empty slots ($e^{-1} \approx 36.8\%$) collide with $\uR = \hex{00}$. Moreover, writing and probing $3{,}375$ coset tables across $2^{184}$ states performs $2 \times 15^3 \times 2^{184} = 2^{196.72}$ random accesses to a $2^{151.72}$-block buffer ($+4.72$ bits above $2^{192}$ exhaustive search), so even the nominal $2^{189.08}$ figure relies entirely on dividing each huge-memory random access by $204 \approx 2^{7.67}$.

\end{document}